\documentclass[12pt,a4paper,twoside,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs,graphicx,tikz}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,hmargin=23mm,top=36mm,bottom=36mm,
            headheight=10pt,headsep=13pt,footskip=13pt]{geometry}
\usepackage[hidelinks,bookmarksnumbered,bookmarksdepth=2]{hyperref}
\hypersetup{pdftitle={Shifted correlations and eighth moments in Dirichlet's divisor problem},
 pdfauthor={Junhao Liao},
 pdfsubject={The exponent 132/425 and an endpoint refinement}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\eps}{\varepsilon}
\newcommand{\TT}{\mathbb T}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\RR}{\mathbb R}
\newcommand{\av}{\mathop{\rm Avg}\nolimits}
\newcommand{\cD}{\mathcal D}
\newcommand{\cZ}{\mathcal Z}

\newcommand{\cA}{\mathcal A}
\newcommand{\cC}{\mathcal C}
\newcommand{\cR}{\mathcal R}
\newcommand{\dd}{\,d}

\allowdisplaybreaks[2]
\title[Shifted correlations in Dirichlet's divisor problem]
{Shifted correlations and a bound\\ in Dirichlet's divisor problem}
\author[Junhao Liao]{Junhao Liao}
\newcommand{\institution}{East China Normal University, Shanghai, China}
\newcommand{\authoremail}{51255500031@stu.ecnu.edu.cn}
\makeatletter
\let\amssetauthors\@setauthors
\renewcommand{\@setauthors}{%
  \amssetauthors
  \vspace{2pt}%
  {\centering\footnotesize
   \institution\par
   \href{mailto:\authoremail}{\texttt{\authoremail}}\par}%
  \vspace{5pt}}
\makeatother
\thanks{For the AI disclosure and the author's statement of responsibility, see
Sections~\ref{sec:AI} and~\ref{sec:responsibility}.}
\date{December 21, 2026. Revised draft for independent review}
\begin{document}
\lefthyphenmin=2 \righthyphenmin=3
\begin{abstract}
We give an argument for the estimate
$\Delta(X)\ll_\varepsilon X^{132/425+\varepsilon}$ in Dirichlet's
divisor problem. A further optimization gives the exponent
$55003/177093$. In the third transformation we complete two linear
cuts and keep the angular maximum inside the norm. Grouping the
children of a cap on a fixed grid lets us apply Euclidean cone
estimates on finite windows while preserving both horizontal periods.
After Hu's triple-zero test we estimate the full correlation for each
remaining horizontal difference. An average over lattice directions,
a fourth moment on individual caps and a pointwise estimate on the
finest caps give a recursion for the sixth and eighth moments.
We compare the resulting bounds over the full parameter range.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}
Write $d(n)=\sum_{a\mid n}1$ and let $\gamma$ denote Euler's constant.
Dirichlet's divisor problem concerns the size of
\begin{equation}\label{eq:Delta}
 \Delta(X)=\sum_{1\le n\le X}d(n)-X\log X-(2\gamma-1)X .
\end{equation}
The hyperbola method gives $\Delta(X)\ll X^{1/2}$. We seek the
smallest exponent $\theta$ for which
\[
  \Delta(X)\ll_\eps X^{\theta+\eps}\qquad(\eps>0).
\]
The conjectured value is $1/4$. Table~\ref{tab:history} records selected
steps towards this conjecture.

\subsection{The advance of Li and Yang in 2023}
For twenty years the benchmark was Huxley's exponent $131/416$
\cite{HuxleyIII}. In 2023 Xiaochun Li and Xuerui Yang
\cite[Theorem~1.2 and Definition~1.1]{LY} obtained
\[
 \theta_{\rm LY}=\frac{3292+25\sqrt{1717}}{13762}
 =0.314483175974\ldots < \frac{131}{416}=0.314903846153\ldots .
\]
They proved the same exponent for Gauss's circle problem, with $X$
denoting the square of the radius.

To see where Li and Yang gained, recall how the double large sieve
enters the Bombieri--Iwaniec method \cite{BI,IM}. The first spacing
problem concerns near coincidences among transformed frequencies.
The second concerns the clustering of sampling points from different
Farey arcs. Li and Yang retained Huxley's second-spacing estimates.
Their improvement came from the first problem.

In the sum of \cite[(3.1)]{LY}, each frequency lies on a cone. Indeed,
\[
   \xi=(\ell,k\ell,\ell\sqrt{k})
   \quad\Longrightarrow\quad \xi_1\xi_2=\xi_3^2 .
\]
For an even moment one can expand the integral and count solutions
of a system of equations and inequalities. This procedure is
unavailable at nonintegral orders. By applying the small-cap
decoupling theorem of Guth and Maldague \cite{GM} to the cone, Li
and Yang obtained estimates for real orders $4<q\le 9/2$ under the
scale conditions of \cite[Proposition~3.1]{LY}. The freedom to choose
$q$ above $4$ allowed them to improve the final exponent while keeping
the second-spacing estimates fixed.

\begin{table}[htbp]
\caption{Selected exponents for Dirichlet's divisor problem}
\label{tab:history}
\centering
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llcr@{}}
\toprule
Year & Authors & Exponent $\theta$ & Approximation\\
\midrule
1849 & Dirichlet & $1/2$ & $0.50000000$\\
1903 & Vorono\"i & $1/3$ & $0.33333333$\\
1928 & van der Corput & $27/82$ & $0.32926829$\\
1985 & Kolesnik & $139/429$ & $0.32400932$\\
1988 & Iwaniec and Mozzochi \cite{IM} & $7/22$ & $0.31818182$\\
1993 & Huxley \cite{HuxleyII} & $23/73$ & $0.31506849$\\
2003 & Huxley \cite{HuxleyIII} & $131/416$ & $0.31490385$\\
\textbf{2023} & \textbf{Li and Yang} \cite{LY} & $\theta_{\rm LY}$ & $\mathbf{0.31448318}$\\
2026 & Hu \cite{HuFirst} & $573/1828$ & $0.31345733$\\
2026 & Cen, Gao, Zhang and Zhang \cite{CGZZ} & $209/670$ & $0.31194030$\\
2026 & Hu \cite{Hu} & $295/949$ & $0.31085353$\\
\bottomrule
\end{tabular*}
\par\smallskip
\begin{minipage}{\linewidth}
\footnotesize
 The entries from
2023 onward include preprints. The divisor exponent $209/670$ follows
from the reciprocal-sum estimate in \cite[Theorem~1.2]{CGZZ} via
the reduction in \cite[\S2]{Hu}.
\end{minipage}
\end{table}

\subsection{From first spacing to shifted correlations}
Hu \cite{HuFirst} refined the first-spacing estimate of Li and Yang.
A further transformation reveals additional arithmetic structure.
Xiyu Hu \cite[Theorem 1.2 and \S8]{Hu} obtains the exponent $295/949$
by combining a third van der Corput transformation with a count of
integer differences. The transformed frequencies lie on rational
rays. Two of the four physical coordinates are periodic, so their
integrals impose exact integer equations. The other two coordinates
are integrated over finite intervals. The accuracy of the two
resulting inequalities depends on the angular scale. This distinction
allows a rational test function with a triple zero to restrict the integer
differences to a thin strip.

Our starting point is that each difference in this strip still
carries a sum over its possible endpoints. Its phase is a difference
of two homogeneous functions. A second difference in a suitable lattice
direction has a nondegenerate Hessian. We use a single direction for
short shifts and an average over directions for the remaining shifts.

\begin{theorem}[Divisor estimate]\label{thm:main}
For every $\eps>0$ and every $X\ge2$,
\begin{equation}\label{eq:target}
 \boxed{\displaystyle \Delta(X)\ll_\eps X^{132/425+\eps}.}
\end{equation}
\end{theorem}

The gain over the exponent of Hu~\cite{Hu} is
\[
 \frac{295}{949}-\frac{132}{425}=\frac{107}{403325}.
\]
The fraction in \eqref{eq:target} is chosen to give a short statement.
In Section~\ref{sec:endpoint-refinement} we balance the two
estimates more closely to obtain the exponent $55003/177093$ in
Corollary~\ref{cor:endpoint-refinement}. 
\subsection{Why the coefficient matters}\label{sec:coeff}
For two angular intervals $I,J$, let $G_I,G_J$ denote the exponential
sums in frozen coordinates, defined in \eqref{eq:frozen}. At a fixed
vertical point write $x=(\alpha,\omega)$, and put
\[
 A_I(d)=\int_{\TT^2}|G_I(x)|^2e(-d\cdot x)\dd x,\qquad
 C_J(d)=\int_{\TT^2}|G_J(x)|^6e(-d\cdot x)\dd x .
\]
Write $e(u)=\exp(2\pi i u)$. The integral over $\TT^2$ of
$|G_I|^2|G_J|^6$ is $\sum_{d\in\ZZ^2}A_I(d)C_J(-d)$.
After vertical integration, an inadmissible $d$ contributes zero.
For each remaining $d$ we can bound $|C_J(-d)|$ by $C_J(0)$.
If we also bound $A_I(d)$ by the number of its summands, we lose
all cancellation between different choices of the first endpoint.
To recover some of it, we estimate the \emph{whole} coefficient
$A_I(d)$ before summing over admissible differences. The order of
these steps is essential.

The sixth moment here is the normalized integral of $|G_J|^6$.
Repeating the same construction for this integral leaves a fourth
moment. The resulting sequence of mixed products is
\[
    |G_I|^2|G_J|^6,\qquad |G_I|^2|G_J|^4,\qquad
    |G_I|^2|G_J|^2.
\]
All the moments in this sequence concern transformed sums. 
\subsection{Plan of the proof}
A general bounded array can cancel the phase at a point. In
Proposition~\ref{prop:transfer} we preserve smooth amplitudes and retain
the angular maximum inside the norm. Proposition~\ref{prop:windows}
applies square function and decoupling estimates on a fixed grid.
Section~\ref{sec:return} sums over physical cells before taking the
supremum over fixed amplitudes.

Sections~\ref{sec:quartic}--\ref{sec:directions} treat the fourth
moment, the pointwise estimate on the finest caps, the integer strip
and the average over shift directions. Section~\ref{sec:rec} gives
a five-step recursion for the eighth moment.
Section~\ref{sec:global} combines it with the complementary bounds
in \cite{CGZZ,Hu}.

\subsection{AI statement and personal background}\label{sec:AI}
I first encountered Dirichlet's divisor problem in May 2023, during
the second semester of my first year as a master's student. I read
about it in \emph{Introduction to Analytic Number Theory}
\cite[\S3.5]{Apostol} and began to follow the references in the book.
What stayed with me was how long Huxley's bound \cite{HuxleyIII}
had stood. Later that year, I learned of the improvement by
Xiaochun Li and Xuerui Yang \cite{LY}. I wanted to take their work
further. I often thought of writing to Xuerui Yang to discuss the
problem, but I never quite found the courage to do so.

The pointwise problem was beyond my reach at the time, so I looked
for a related question. While searching the China National Knowledge
Infrastructure (CNKI), I came across Wenguang Zhai's work on higher
moments of $\Delta(x)$ \cite{ZhaiI,ZhaiII}. I am particularly grateful
to Zhai for the methods I learned from those papers. They gave me
a way to begin my master's thesis on the eighth moment
$\int_1^X \Delta(x)^8\dd x$. I spent about six months on the
calculations. Junjie Liao and I posted our work as
\href{https://arxiv.org/abs/2507.19528v1}{\mbox{arXiv:2507.19528v1}}
\cite{Liao}. I am still unsure whether all of those calculations are
correct. In the present paper the eighth moment is an integral of
$|G|^8$ for a transformed exponential sum $G$, as explained in
Section~\ref{sec:coeff}. None of the estimates from our joint preprint is
used here.

I continued to follow progress on both the pointwise problem and
higher moments. In the summer of 2026 I tried to improve the pointwise
bound using ChatGPT (GPT-5.6) and DeepSeek, without success. Work
then kept me away from the problem for about half a year. When I
returned to it, I read the algebraic argument in Xiyu Hu's
paper \cite[\S8]{Hu}. Hu used a test function with a triple zero to
restrict two integer differences to a thin strip. I found myself
wondering whether the terms left inside the strip might still cancel
one another.

The pace of progress in AI surprised me. I gave ChatGPT the papers
and asked it to explore ways to improve the bound. I chose to present
the exponent $132/425$. 

\subsection{Author's responsibility}\label{sec:responsibility}
I take sole responsibility for this manuscript, its claims and
references, the decision to share it, and any corrections. I am still
learning the method and have not independently verified every step of
the AI-generated argument. The code checks rational inequalities and selected symbolic identities.

I invite readers to point out errors, especially in the treatment of
moving cuts, fixed amplitudes and angular averages. I will continue
to study the problem and hope this draft can make a small contribution
towards the conjectured exponent $1/4$.

\section{Notation and reduction to reciprocal sums}\label{sec:reduce}
Set $\beta=132/425$ and $T=4X$. We use $A\lesssim B$ to mean
$A\ll_\eps T^\eps B$ for arbitrarily small $\eps>0$. The small
parameters in the localization are chosen in the order
$0<\eta\ll\kappa\ll\eps$. A fixed number of losses
$Y^{O(\kappa)}$ or $Y^{O(\eta)}$ is allowed in this notation.
All scales are polynomially bounded in $T$. Norms with a subscript
$\#$ and averages over boxes use probability measure. We write
$\TT=\RR/\ZZ$, $u_+=\max(u,0)$ and use half-open intervals for
partitions. A cap means a subinterval of the slope parameter.

Let $\psi(x)=x-\lfloor x\rfloor-1/2$. The hyperbola identity, with
$N_0=\lfloor\sqrt X\rfloor$, gives
\[
 \sum_{n\le X}d(n)=2\sum_{n\le N_0}\lfloor X/n\rfloor-N_0^2 .
\]
Using $\sum_{n\le N_0}n^{-1}=\log N_0+\gamma+(2N_0)^{-1}
+O(N_0^{-2})$ yields
\begin{equation}\label{eq:psi}
 \Delta(X)=-2\sum_{n\le\sqrt X}\psi(X/n)+O(1).
\end{equation}
It is enough to work with nonintegral $X$ and pass to the right
limit at integers.

Let $\mathcal I\subset[M,2M]$, $H\le H'\le2H$, and define
\begin{equation}\label{eq:S}
 S=\sum_{H\le j<H'}\ \sum_{n\in\mathcal I\cap\ZZ}
                  e\left(\frac{jT}{4n}\right).
\end{equation}
For $M<2T^\beta$ the trivial estimate in \eqref{eq:psi} suffices.
Otherwise use the upper and lower trigonometric approximations of
Vaaler \cite{Vaaler} with degree $\lfloor MT^{-\beta}\rfloor$.
The constant term costs $O(T^\beta)$ on this block. On a dyadic
interval $j\asymp H$, the Fourier coefficients have size and total
variation $O(1/H)$. Indeed, if $J=\lfloor MT^{-\beta}\rfloor$,
the coefficients at $1\le j\le J$ of the two approximants are
\[
 -\frac{W_0(j/(J+1))}{2\pi i j}
 \ \pm\ \frac{1-j/(J+1)}{2(J+1)},\qquad
 W_0(u)=\pi u(1-u)\cot(\pi u)+u.
\]
Both $W_0$ and its first derivative extend continuously to the
endpoints. Take $H'=\min(2H,J+1)$ on the last block.
Partial summation and complex conjugation reduce the problem to
\begin{equation}\label{eq:block}
 \frac{|S|}{H}\lesssim T^\beta,\qquad
 1\le H\le MT^{-\beta},\qquad M\le T^{1/2}.
\end{equation}
Logarithmic losses can be absorbed in $T^\eps$. We put
\[
 M=T^m,\quad H=T^h,\quad \rho=HT/M=T^p,\quad
 \tau=1-p=m-h,\qquad \beta\le\tau\le m\le1/2 .
\]
The symbol $h$ is also used for a dual integer after the third
transformation. Exponents of $T$ will always be identified as such.

\section{Sampling on the Farey arcs}\label{sec:sampling}

We use the normalization of \cite[(3.1), (9.3)]{Hu}. For an interval
length $N\asymp T^n$ put
\begin{equation}\label{eq:scales}
\begin{gathered}
 R^2\asymp M^3/(NT),\quad Q=tR,\quad W=H/R,\quad d_0=t^{-2},
 \quad 1\le t\ll W,\\
 K\asymp Nt/R,\qquad L\asymp Wt,\qquad
 Y=HN/R^2\asymp KLd_0 .
\end{gathered}
\end{equation}
Write $R\asymp T^r$, $W\asymp T^w$, $Y\asymp T^y$. We choose $N,R$
to be integers, with rounding understood in these comparisons. The
scale conditions in this section are
\[
 n>1/10,\quad 0<r<h<n<m,\quad 2r>h,\quad
 4m>h+3n+1,\quad m>y ,
\]
all with fixed positive margins. In particular,
\[
 H/R^2+HN^2/(MR^2)=o(1),\qquad H/N=o(1),\qquad Y=o(M).
\]

For $k\asymp K$, $\ell\asymp L$ define
\[
 y_{k\ell}=(k\ell,\ell,\ell\sqrt k,\ell/\sqrt k),\qquad
 E=(KL,L,L\sqrt K,L/\sqrt K).
\]
Let $\mathcal E$ range over intersections of this dyadic block with
independent intervals in $k,\ell,\ell/\sqrt k$. For
$\mu\in\{0,1\}^4$ put
\[
 F_\mu^*(x)=\sup_{\mathcal E}
 \left|\sum_{(k,\ell)\in\mathcal E}
 \prod_{i=1}^4(y_{k\ell,i}/E_i)^{\mu_i}e(x\cdot y_{k\ell})\right|,
 \qquad D_q=\frac{\max_\mu\|F_\mu^*\|_{q,\#}}{\sqrt{KL}} .
\]
The norm uses Haar probability measure on the horizontal torus and
normalized Lebesgue measure on the last two intervals of
\[
 \Omega=\TT^2\times[c_3d_0\sqrt K,C_3d_0\sqrt K]
                 \times[-C_4d_0\sqrt K,C_4d_0\sqrt K].
\]
The constants $0<c_3<C_3$ and $C_4>0$ are fixed so as to include all
the sample points. Positivity of the third coordinate keeps the
curvature in the third transformation away from zero at its natural
scale.

Denote by $n_Q$ the number of retained arcs in a denominator block
$Q\le d<2Q$ and by $\mathcal B_Q$ their four-coordinate pair count
as in \cite[(5.9)]{CGZZ}. Up to a total error
$\lesssim M/\sqrt{HN}$, the contribution $E_Q$ of such a block to
$|S|/H$ satisfies, for $2\le q<\infty$,
\begin{equation}\label{eq:sampling}
 E_Q\lesssim \frac{R^2\sqrt{KL}}{HQ}\,
 \mathcal P^{1/q}n_Q^{1-2/q}\mathcal B_Q^{1/q}D_q,\qquad
 \mathcal P\asymp H^4N^2Q^2/R^8 .
\end{equation}
On the right we take the maximum over a bounded number of dyadic
choices of $K,L$ satisfying \eqref{eq:scales}.

\subsection{A uniform choice of length}
Throughout the application of \eqref{eq:sampling} we take
\begin{equation}\label{eq:uniform}
 N\asymp M\rho^{-2/5},\qquad D=5-p-10m,\qquad X_0=T/M^2 .
\end{equation}
Write $n_0=M/N$. Then
\[
 \begin{gathered}
 n_0\asymp Y^2,\qquad X_0R^2\asymp n_0,\qquad X_0/Y\asymp T^{D/5},\\
 n=m-2p/5,\quad r=m+p/5-1/2,\quad w=4p/5-1/2,\quad y=p/5 .
 \end{gathered}
\]
We will show that $n_Q\ll n_0t^{-2}$ and
\begin{align*}
 \mathcal B_Q
 &\ll n_Q(1+X_0/Y)+X_0^2(1+t^2)(R^2/Y)^2\\
 &\ll n_0(t^2+t^{-2}T^{D/5})\ll n_0t^2T^{D_+/5}.
\end{align*}
Since $\mathcal P\asymp W^2 n_0t^2$, \eqref{eq:sampling} then gives
\begin{equation}\label{eq:cost}
 E_Q\lesssim\frac M{\sqrt{HN}}W^{2/q}T^{D_+/(5q)}t^{-2+8/q}D_q .
\end{equation}
In particular the power of $t$ preceding $D_8$ is $-1$.

\subsection{The maximal sum after the third transformation}
For a fixed centre $\bar v$ let
\[
 \lambda=\ell/L,\qquad s=(h/\ell-\bar v)/d_0,\qquad
 \ell\asymp L,\quad h\in\ZZ .
\]
On a product of bounded slope and $V$ intervals assume $s-V\asymp1$.
Take $U\asymp Y$ in an interval of length comparable to $Y$ and the
$V$ interval of length comparable to one. We allow a fixed finite
collection of these products, with room for small fixed enlargements.
Set
\begin{equation}\label{eq:moving}
 S_{I,c}=\sum_{s\in I}c(\lambda,s)
  e\left(\ell\alpha+h\omega+\frac{\lambda U}{s-V}\right).
\end{equation}
The sum runs over the integer pairs just specified. Here $I$ is any
subinterval of the slope range and $c$ is a fixed smooth amplitude
supported on a fixed enlarged rectangle with $\|c\|_{C^{40}}\le1$.
A fixed radial interval cut is allowed. The norm below uses
$(\alpha,\omega,U,V)$ on $\TT^2$ times the indicated rectangle,
with the same convention on measures as before.

\begin{proposition}[Sampling and smooth maximal transfer]\label{prop:transfer}
Under the scale conditions above and \eqref{eq:uniform},
\eqref{eq:sampling} holds with the stated total error and pair
count, hence so does \eqref{eq:cost}. Moreover,
\begin{equation}\label{eq:transfer}
 D_8\lesssim t+W^{-1}\sup_{\bar v,c}
             \left\|\sup_I|S_{I,c}|\right\|_{8,\#}.
\end{equation}
Each amplitude inside a norm is independent of the physical variables.
This includes the range $N/R\le W^2$.
\end{proposition}

The condition $n-r>2w$ of \cite[(9.5)]{Hu} would require
\[
 n-r-2w=\frac32-\frac{11p}5>0,\qquad p<15/22 .
\]
The difference is $-1/850$ at $p=58/85$ and $-139/118062$ at
$p=40280/59031$. The proof below uses the smaller scale ratios
$H/N$ and $H/R^2$ directly. It also keeps the angular maximum inside
the norm, which permits the restriction to smooth amplitudes in
\eqref{eq:transfer}.

\subsection{Farey dissection and major arcs}
\noindent\emph{Proof of Proposition~\ref{prop:transfer}.}
We give the two transformations of \cite[\S5.4]{CGZZ} and the
sampling and pair arguments of \cite[\S\S3, 6]{Hu} in detail to
specify the uniformity in $N$. Put
\[
 f(x)=T/(4x)+j_0x,\qquad j_0=\lceil 2T/M^2\rceil .
\]
The added linear term does not affect \eqref{eq:S}. On
$[M-4N,2M+2N]$ we have $f''\asymp(NR^2)^{-1}$ and
$|f'''|\ll(MNR^2)^{-1}$. Cover $[M,2M]$ by consecutive intervals
$I$ of length $N$, retaining the actual cuts at the ends of the sum.
The intervals $J_I=f'(I-2N)$ have disjoint interiors and length
$\asymp R^{-2}$.

In each $J_I$ choose a reduced fraction $a/d$ of least denominator
among those with $d\ge R$. Suppose $D_0\ge C R$ and $d>D_0$.
Every reduced fraction in $J_I$ of denominator at most $D_0$ has
denominator less than $R$. These fractions are separated by at least
$R^{-2}$, so there are $O(1)$ of them. Some gap in the Farey sequence
of order $\lfloor D_0\rfloor$, extended periodically, thus intersects
$J_I$ in length $\gg R^{-2}$. Its endpoint denominators $b\le b'$
satisfy $b+b'>\lfloor D_0\rfloor$ and the gap has length $1/(bb')$.
Consequently $b\ll R^2/D_0$ and all of $J_I$ lies within
$O(1/(bD_0))$ of the endpoint $a_0/b$. For each $b$ there are
$O(X_0 b)$ possible numerators, since $X_0\ge1$ and $|f'|\ll X_0$.
Each neighbourhood contains $O(R^2/(bD_0))$ such $J_I$. Hence
\[
 \#\{I:d>D_0\}\ll
 \sum_{b\ll R^2/D_0}X_0 b\frac{R^2}{bD_0}
 \ll n_0(R/D_0)^2 .
\]
Taking $D_0=Q/2$ for large $Q/R$, and using the total number of
intervals otherwise, gives $n_Q\ll n_0t^{-2}$.

For a small fixed $c_*>0$ remove the arcs in the original variable
given by
\[
 |f'(x)-a_0/b|\le C_1/(bH),\qquad
 1\le b\le C_2R^2/H,\qquad (a_0,b)=1 .
\]
The preceding argument with $D_0=c_*H$ shows that these arcs cover all
intervals with $d>c_*H$ if $C_1,C_2$ are sufficiently large. Indeed,
translating the interval by $2N$ changes $f'$ by $O(R^{-2})$.
The arcs are disjoint since distinct fractions are separated by at
least $1/(bb')$ and $(b+b')/H=o(1)$. Their gaps on the derivative
axis are $\gg H^2/R^4$, much larger than $R^{-2}$. Thus at most two
pieces of each $I$ remain, and both use the same sample point.

A removed arc has length $\ll NR^2/(bH)$. For $H\le j<H'$ with
$\|ja_0/b\|\le4C_1/b$, where $\|\cdot\|$ denotes distance to the
nearest integer, the second derivative test bounds the sum of
$e(jf(x))$ on the arc by $O(R\sqrt{N/H})$. There are $O(H/b)$ such
$j$. For the other $j$ the first derivative test gives
$O(\|ja_0/b\|^{-1})$, totalling $O(H\log(2b))$. Each arc therefore
costs $\lesssim (R/b)\sqrt{HN}$, using $b\ll R^2/H$, $R\ll H$
and $H\ll N$. Summing gives a total cost
\[
 \lesssim\sum_{b\ll R^2/H} X_0 b\frac Rb\sqrt{HN}
 \ll M\sqrt{H/N}\,(R/H)\ll M\sqrt{H/N}.
\]
Here each arc is intersected with the original summation interval
before estimation, without subdivision at the endpoints of the $I$.

\subsection{Two transformations with endpoint errors}
Fix a retained $I$ and a subinterval of one of its remaining pieces.
Let $m_I$ be an integer nearest to the point $\xi\in I-2N$ with
$f'(\xi)=a/d$. Write $x=n-m_I\asymp N$ and put
\[
 \gamma=\tfrac12 f''(m_I),\qquad d f(m_I)=b_I+\kappa,\qquad
 b_I\in\ZZ,\quad 0\le\kappa<1 .
\]
Here $\kappa$ is local to the arc. By Taylor's formula,
\[
 \begin{aligned}
 f(m_I+x)&=(b_I+\kappa+ax)/d+\gamma x^2+E(x),\\
 H(\|E\|_\infty+N\|E'\|_\infty)&\ll H/R^2+HN^2/(MR^2).
 \end{aligned}
\]
Thus $e(jE(x))$ has bounded first and mixed first derivatives in
$(j/H,x/N)$. Two partial summations reduce the problem to arbitrary
subrectangles $H_-\le j\le H_+$, $N_-\le x\le N_+$ with $E$ omitted.
As in \eqref{eq:scales}, $K\asymp NQ/R^2$ and $L\asymp HQ/R^2$.

\smallskip
\noindent\emph{The first transformation.}
For fixed $j$, the phase in $x$ is $\phi(x)=jax/d+j\gamma x^2$.
Let $\nu_0$ be a nearest integer to $ja/d$. Since
$|\phi'-ja/d|\ll H/R^2=o(1)$, the Poisson integrals other than the
one at $\nu_0$ contribute $O(1)$ in total. Indeed, integrate once by
parts. For $u=\nu-\nu_0\ne0$, the reciprocal endpoint denominator is
$-1/u+O(u^{-2})$. The leading terms in a symmetric truncation are
bounded by the uniform estimate
$\sum_{k=1}^B\sin(2\pi kx)/k=O(1)$, and the remaining integrals sum
absolutely to $O(\int|\phi''|)=O(1)$. The half weights at integral
endpoints cost $O(1)$ as well.

For $\nu_0$, complete the square. Keep the full Fresnel integral when
the stationary point lies in the interval, estimating the tails in
either case. At each endpoint $z=N_-,N_+$ the error is
\[
 \ll\min\left(R\sqrt{N/H},\ \|j(a/d+2\gamma z)\|^{-1}\right).
\]
The residue classes with $\|ja/d\|>C H/R^2$ contribute
$O(H\log(2d))$ in all for sufficiently large $C$. There are
$O(Hd/R^2)$ other classes since $d\ge R$ and $H/R\gg1$.
Within any such class the step in $2\gamma zj$ is $\asymp d/R^2$
and the total variation is $o(1)$. The nearest term and a harmonic
sum bound the contribution per class by
$O(R\sqrt{N/H}+(R^2/d)\log T)$. The error on the arc is therefore
\[
 \lesssim H+\frac{Hd}{R^2}
             \left(R\sqrt{N/H}+\frac{R^2}{d}\right)
 \ll t\sqrt{HN}.
\]

Put $\ell=d\nu-aj$ and let $0\le\bar a<d$ denote the inverse of
$a$ modulo $d$. At stationarity $x=\ell/(2\gamma dj)$, whence
$\ell\asymp L$ and $j\equiv j_\ell=-\bar a\ell\pmod d$.
Including the constant part of the phase, we obtain the main sum
\[
 \sum_{\ell\asymp L}e(1/8-\bar a b_I\ell/d)
 \sum_{j\in J_\ell\cap(j_\ell+d\ZZ)}
 \frac{e\big(\kappa j/d-\ell^2/(4\gamma d^2j)\big)}{\sqrt{2\gamma j}},
\]
where
\[
 J_\ell=[H_-,H_+]\cap
 \left[\frac{\ell}{2\gamma dN_+},\frac{\ell}{2\gamma dN_-}\right].
\]

\smallskip
\noindent\emph{The second transformation.}
Put $j=j_\ell+dv$ and denote by $\Phi(v)$ and $A(v)$ the phase and
amplitude in the inner sum. Let $J_v$ be the preimage of $J_\ell$.
With
\[
 U_0=H/d,\qquad \Lambda=Nd^2/(HR^2),\qquad A_0=R\sqrt{N/H}
\]
we have $U_0\gg1$, $\Lambda\gg N/H\gg1$, and
\[
 \begin{gathered}
 -\Phi''\asymp\Lambda,\qquad
 |\Phi^{(i)}|\ll\Lambda U_0^{2-i}\quad(3\le i\le5),\\
 |A^{(i)}|\ll A_0U_0^{-i}\quad(0\le i\le2).
 \end{gathered}
\]
The interval transformation gives one stationary term for each
$k\in\Phi'(J_v)\cap\ZZ$, with total error $O(A_0\log T)$ per $\ell$.

Here are details of this error bound. In Poisson summation the exterior
frequencies at distances between $1$ and $O(\Lambda U_0)$ from the
derivative interval contribute a harmonic sum times $O(A_0)$ by the
first derivative integral estimate. The bounded number at distance
less than $1$ cost $O(A_0/\sqrt\Lambda)$ each by the second derivative
estimate. For the further tail, truncate symmetrically about an integer
near a point of the derivative interval and integrate once by parts.
The endpoint terms use the same sine sum as above. The integral with
$A'$ uses this sum and $\int |A'|\ll A_0$. The error in expanding the
reciprocal denominator is $O(\Lambda U_0/|u|^2)$ at offset $u$ from
the centre. The integrals involving $\Phi''$ likewise sum absolutely
to $O(A_0)$.

For an interior frequency with $\Phi'(v_*)=k$ set
\[
 z=\operatorname{sgn}(v-v_*)\sqrt{
    2\big(\Phi(v_*)-\Phi(v)+k(v-v_*)\big)/\Lambda}.
\]
Taylor's integral remainder and the derivative bounds show that
$dz/dv\asymp1$ and $g(z)=A(v)\,dv/dz$ satisfies
$|g^{(i)}|\ll A_0U_0^{-i}$ for $0\le i\le2$.
Write $g(z)=g(0)+zg_1(z)$. Integrating the second term by parts once
costs $O(A_0/(\Lambda U_0))$. Completing the Fresnel integral for
the first term costs, at each endpoint $v_e$,
\[
 O\left(A_0\min\{\Lambda^{-1/2},|\Phi'(v_e)-k|^{-1}\}\right).
\]
At a zero denominator use the first bound, which also allows for a
stationary point at an endpoint. Summing over $k$ proves the claim.

The original stationary coordinates and the phase are
\[
 \begin{gathered}
 j_*=\frac{\ell}{2\sqrt{\gamma d(k-\kappa)}},\qquad
 x_*=\sqrt{\frac{k-\kappa}{\gamma d}},\\
 \Phi(v_*)-kv_*=-\frac{\ell\sqrt{k-\kappa}}{\sqrt{\gamma d^3}}+kj_\ell/d .
 \end{gathered}
\]
Here $k\asymp K$. The constant phases $1/8$ and $-1/8$ cancel.
Writing $t_I=(\gamma d^3)^{-1/2}$ gives the main term of
\cite[(5.17)]{CGZZ},
\[
 \sum_{\substack{x_*\in[N_-,N_+]\\ j_*\in[H_-,H_+]}}
 \frac{e\big(-\bar a\ell(k+b_I)/d-t_I\ell\sqrt{k-\kappa}\big)}
      {2\sqrt{\gamma d(k-\kappa)}} .
\]
The total error in this transformation is
$\lesssim LA_0\asymp t\sqrt{HN}$ on the arc. Replacing $k-\kappa$
by $k$ in the two cutoffs alone changes at most two integers for
each fixed $\ell$, since the allowed set is a single interval.
This costs $O(LR^2/Q)=O(H)$ per arc. The errors in the two
transformations and cutoffs sum to
\[
 \lesssim \sum_{t\ {\rm dyadic}}n_0t^{-2}(t\sqrt{HN}+H)
 \ll M\sqrt{H/N}.
\]
After division by $H$ we have the error asserted in
\eqref{eq:sampling}.

\subsection{The sampling inequality}
Take complex conjugates and set
\[
 X_I=(\bar a/d,\{\bar a b_I/d\},t_I,-\kappa t_I/2),
\]
where braces indicate fractional part. The phase is $X_I\cdot y_{k\ell}$
plus
\[
 t_I\ell\left(\sqrt{k-\kappa}-\sqrt k+\frac{\kappa}{2\sqrt k}\right).
\]
This remainder and all its fixed derivatives in $k/K,\ell/L$ are
$O(t_I L K^{-3/2})=O(H/(Nt^2))$. Dividing the amplitude by $R^2/Q$
also gives bounded derivatives. The remaining cuts are intervals in
$k$ and $\ell/\sqrt k$. Partial summation of the smooth factor on a
bounded number of dyadic rectangles now gives the majorant
$O((R^2/Q) F_0^*(X_I))$ on each rectangle.

Since $t_I\asymp d_0\sqrt K$, partition $\Omega$ into equal cells
with side lengths comparable to sufficiently small fixed multiples
of $1/E_i$. The numbers of subdivisions in the last two coordinates are
$\asymp d_0KL\asymp Y$ and $\asymp d_0L\asymp W/t\gg1$. Thus
\[
 \mathcal P\asymp K^2L^4d_0^2\asymp H^4N^2Q^2/R^8 .
\]
For samples in one cell, the first two differences have sizes
$O(1/(KL))$ and $O(1/L)$. We use ordinary distance on $[0,1)$ for
the first and distance modulo one for the second. Moreover,
\[
 \left|\frac{\gamma' d'^3}{\gamma d^3}-1\right|\ll Y^{-1},
 \qquad |\kappa-\kappa'|\ll(d_0L)^{-1}+Y^{-1}\ll Q/H .
\]
The constants in the cell sizes can be chosen so that all four
tests of \cite[(5.9)]{CGZZ} hold. Therefore the cell multiplicities
$n_C$ satisfy $\sum_C n_C=n_Q$ and $\sum_C n_C^2\le\mathcal B_Q$.

For fixed cuts, apply the one-dimensional inequality
$\sup_J|g|\le |J|^{-1}\int_J|g|+\int_J|g'|$ in each variable and then
take the supremum over the cuts. This gives
$\sup_C F_0^*\ll\sum_\mu\av_C F_\mu^*$. H\"older's inequality and
interpolation between the $\ell^1$ and $\ell^2$ norms of $(n_C)$ yield
\[
 \sum_I F_0^*(X_I)
 \ll\mathcal P^{1/q}n_Q^{1-2/q}\mathcal B_Q^{1/q}
     \max_\mu\|F_\mu^*\|_{q,\#}.
\]
Multiplication by $R^2/(HQ)$ proves \eqref{eq:sampling}.

\subsection{The pair count}
Set $B=j_0d-a$. Then $B\asymp X_0d$ and $(d,B)=1$.
A fraction belongs to at most two of the $J_I$, so bounded
multiplicity suffices throughout. The equations for $\xi,m_I$ give
\[
 \xi=\tfrac12\sqrt{Td/B},\qquad
 \gamma d^3=2T^{-1/2}(dB)^{3/2}(1+O(M^{-1})).
\]
Since $Y\ll M$, the inverse and curvature tests of
\cite[(5.9)]{CGZZ} imply
\[
 \left\|\frac{\overline B}{d}-\frac{\overline{B'}}{d'}\right\|
 \ll\frac{R^2}{YQ^2},\qquad
 |dB-d'B'|\ll X_0 Q^2/Y .
\]
These are the two conditions of \cite[Lemma 6.1]{Hu}.

For completeness put
\[
 g=\begin{pmatrix}\overline B&(\overline B B-1)/d\\d&B\end{pmatrix},
 \qquad
 g^{-1}g'=\begin{pmatrix}u&b\\v&x\end{pmatrix}.
\]
In $g'$ add a multiple of the second row to the first to realize the
distance modulo one. Then $|v|\ll Z_0=R^2/Y$. For $v=0$ we have
$d'=d$ and $B'\equiv B\pmod d$. The second test allows
$O(1+X_0/Y)$ choices per point. For $C\le |v|<2C$ with $C\ge1$,
the identities $u=(d'-Bv)/d$ and $x=(d+vB')/d'$ give
$|u|,|x|\ll X_0C$. Given $u,v$, the equation $ux-vb=1$ allows
$O(X_0)$ choices of $x$ and determines $b$. There are thus
$O(X_0^2C^2)$ matrices.

For a fixed matrix, write $z=B/d$. The second test gives
\[
 |F(z)|\ll X_0/Y,\quad F(z)=(u+vz)(b+xz)-z,\quad F'(z)=2v(b+xz).
\]
On the interval $b+xz=B'/d\asymp X_0$ the derivative has constant
sign and absolute value $\gg CX_0$. Thus $z$ ranges over an interval
of length $O((CY)^{-1})$. Distinct reduced fractions are separated by
$\gg Q^{-2}$. There are $O(1+Q^2/(CY))$ possible first points, and
the matrix then fixes the second point. Summing over dyadic
$C\ll Z_0$ gives
\[
 \mathcal B_Q\ll n_Q(1+X_0/Y)+X_0^2(1+t^2)(R^2/Y)^2 .
\]
Substitution of the relations following \eqref{eq:uniform} proves
the claimed pair count and \eqref{eq:cost}.

\subsection{The third transformation on an arbitrary interval}
It remains to prove \eqref{eq:transfer}. Put
\[
 A_0=Ld_0\asymp W/t\gg1,\quad KA_0\asymp Y,\quad
 K/L\asymp N/H\gg1,\quad A_0/K\asymp H/(Nt^2)=o(1).
\]
Here $A_0\gg1$ only requires a fixed positive lower bound. Following
\cite[\S4.1]{Hu}, write
\[
 v=x_1,\qquad \alpha=x_2,\qquad x_3=2\sqrt u,\qquad x_4=\omega\sqrt u.
\]
Then $u\asymp Kd_0^2$, $|\omega|\ll1$ and
$dx_3\,dx_4=du\,d\omega$. For fixed $\ell$ combine the cuts in $k$
into a single interval $J\subset[K,2K]$. Write
\[
 \Phi(k)=\ell(kv+2\sqrt{uk}+\omega\sqrt{u/k})
\]
and denote the normalized monomial weight in $F_\mu^*$ by $a(k)$.
Uniformly in fixed derivative orders,
\[
 \begin{gathered}
 -\Phi''(k)\asymp A_0/K,\qquad
 |\Phi^{(j)}(k)|\ll_j A_0 K^{1-j}\quad(j\ge2),\\
 |a^{(j)}(k)|\ll_j K^{-j}\quad(j\ge0).
 \end{gathered}
\]
Put $E'=\Phi'(J)$ and let $\Phi'(k_h)=h$ for $h\in E'$. We claim
\begin{align*}
 \sum_{k\in J\cap\ZZ}a(k)e(\Phi(k))
 &=\sum_{h\in E'\cap\ZZ}
 \frac{a(k_h)}{\sqrt{|\Phi''(k_h)|}}\,
 e\bigl(\Phi(k_h)-hk_h-1/8\bigr)\\
 &\quad+O\left(\sqrt{K/A_0}+\log(2+A_0)\right).
\end{align*}
We include the uniform interval error, for comparison with
\cite[Lemma 5.5.3]{Huxley}.

First use Poisson summation without the amplitude on each subinterval
of $J$, allowing $O(1)$ for endpoint weights. Write $[a_-,a_+]$
for its derivative interval. Keep frequencies within distance $1$
of that interval. Integrating once by parts in each remaining integral,
the interior terms have absolute sum bounded by a constant times
\begin{align*}
 \int_{a_-}^{a_+}\sum_{h\notin[a_--1,a_++1]}\frac{dz}{(z-h)^2}
 &\ll \int_{a_-}^{a_+}
 \left(\frac1{1+z-a_-}+\frac1{1+a_+-z}\right)dz\\
 &\ll\log(2+A_0).
\end{align*}
At each endpoint $x$ we must bound the
symmetric sum of $e(-hx)/(\Phi'(x)-h)$. Centre the sum on a nearest
integer to $\Phi'(x)$ and restore all omitted frequencies except the
central one, at an absolute cost $O(\log(2+A_0))$. Pairing the two
sides leaves a bounded sine sum and a summable $O(j^{-2})$ remainder
at offset $j$. Enlarging the retained frequency set to the one for
all of $J$ adds $O(1+A_0)$ exterior integrals with total cost
$O(\log(2+A_0))$ by the first derivative estimate. Thus we can
use a common truncation for all subintervals. Partial summation and
$\|a\|_\infty+\int_J|a'|\ll1$ give the same error with the amplitude.

The bounded number of retained frequencies outside $E'$ each cost
$O(\sqrt{K/A_0})$ by the second derivative integral estimate.
For $h\in E'$ put
\[
 f(y)=\frac{\Phi(Ky)-hKy}{KA_0},\quad y_h=k_h/K,\quad
 z=\operatorname{sgn}(y-y_h)\sqrt{2(f(y_h)-f(y))}.
\]
Since $-f''\asymp1$ and the higher derivatives are bounded, the
change of variable and its inverse have uniformly bounded derivatives
of every fixed order. Write the transformed amplitude as
$b(0)+zb_1(z)$. Integrating the second term by parts once costs
$O(A_0^{-1})$, including the factor $K$. Extending the constant term
to the real line gives the required Fresnel integral. At each endpoint
$x$ the tail costs
\[
 O\left(\min\left\{\sqrt{K/A_0},\,|\Phi'(x)-h|^{-1}\right\}\right).
\]
Summing over $h$ proves the claim, including the case of stationarity
at an endpoint.

\subsection{The stationary phase and the three interval cuts}
Put $d=h/\ell-v$ and $k_0=u/d^2$. On the stationary range
$d\asymp d_0$. With $a_0=\omega/k_0$, the stationary point is
$k_h=k_0 z^2$, where $z^3-z^2=-a_0/2$ and $z(0)=1$ determines
the analytic branch. Since $a_0=O(1/K)$, we have $k_h-k_0=O(1)$.
Replace $k_h\in J$ by $k_0\in J$ with $d>0$. On a slightly enlarged
interval $|\Phi''|\asymp A_0/K$, so at most $O(1+A_0/K)=O(1)$ dual
integers change at either endpoint. Each costs $O(\sqrt{K/A_0})$.
After summing in $\ell$ and normalizing, all these errors are
\[
 \ll \frac L{\sqrt{KL}}\left(\sqrt{K/A_0}+\log(2+A_0)\right)
 \lesssim t .
\]

The exact phase is
\[
 \Phi(k_h)-hk_h=\frac{\ell u}{d}+\ell\omega d+
 \frac{\ell\omega^2d^3}{u}\,\frac{2z-z^2+a_0/z-1-a_0}{a_0^2}.
\]
Since $z=1-a_0/2+O(a_0^2)$, the quotient extends analytically
through zero. The last term and its fixed derivatives in
$(\ell/L,d/d_0)$ are $O(A_0/K)$. Divide $v$ into intervals of
length comparable to a small fixed multiple of $d_0$, take $\bar v$
to be the centre, and put
\[
 V=(v-\bar v)/d_0,\qquad U=Lu/d_0 .
\]
A bounded number of fixed $s$ intervals suffices for each such
$v$ interval. They may be chosen so that $s-V\asymp1$ on every
relevant product and a small fixed enlargement. Then $U\asymp Y$.
Including $\ell\alpha$, the first two terms of the phase give
\[
 \ell(\alpha-\omega v)+h\omega+\frac{\lambda U}{s-V}.
\]
The three original cuts now become intervals in $\ell$, $h-v\ell$
and $s$, since $\ell/\sqrt{k_0}=(h-v\ell)/\sqrt u$ and $u/d^2$
is decreasing for $d>0$.

Divide the stationary amplitude by $\sqrt{K/A_0}=t\sqrt{K/L}$
and multiply by the exponential of the residual term and the constant
phase. The resulting function has bounded derivatives of each fixed
order in $(\lambda,s)$. Indeed, $k_h/K$ and $-K\Phi''(k_h)/A_0$ are
smooth functions of the normalized variables and the latter is bounded
away from zero. By smooth extension and a cutoff in a fixed larger
rectangle, the function on the required range can be written as
\[
 \sum_{\nu\in\ZZ^2} b_\nu(u,v,\omega)\,
 \chi(\lambda,s)e\bigl((\nu_1\lambda+\nu_2s)/P_0\bigr),
 \qquad |b_\nu|\ll_B(1+|\nu|)^{-B}.
\]
Here $P_0$ is a fixed period and $\chi$ is a fixed smooth cutoff equal
to one on the required range. Divide each cutoff exponential by
$C(1+|\nu|)^{40}$ to obtain an amplitude $c_\nu$ of $C^{40}$ norm
at most one, independent of the physical variables. Taking $B>42$
absorbs these factors in a common summable majorant.

\subsection{Completion of two linear labels}
Fix the small interval containing $v$. Consider all candidate integer
pairs in the enlarged fixed rectangle before imposing the moving
cuts. For each $v\in[0,1)$ there is a rational $a/b$ depending only
on $v$ and this set, with $1\le b\ll L$ and $|a|\ll L$, for which
$bh-a\ell$ has the same weak ordering as $h-v\ell$. The crossings
are rationals of denominator $O(L)$. At a crossing take the crossing
itself and in a gap take the mediant of its endpoints, adding $0,1$
as endpoints if necessary. This gives a measurable piecewise constant
choice. More generally, replacing $h$ by $h-m\ell$ and translating
$\alpha$ by $m\omega$ with $m=\lfloor\bar v\rfloor$ reduces an
arbitrary centre to a bounded one.

Choose a common integer modulus $P\asymp 1+L^2$ so large that the
spans of both $\ell$ and $bh-a\ell$ are less than $P/2$. Represent
each interval cut in these two labels by a cyclic interval modulo $P$.
Using symmetric representatives $j$, the Fourier coefficients are
bounded by $C/(1+|j|)$ independently of the endpoints. Insert both
expansions and use this common majorant before taking any supremum
in the endpoints. Keep the $s$ interval as a maximum. For each fixed
$\nu,j_1,j_2$ we obtain
\[
 \sup_I\left|S_{I,c_\nu}\left(
   \alpha-\omega v+\frac{j_1-a j_2}{P},\
   \omega+\frac{b j_2}{P},\,U,V\right)\right|.
\]
For fixed $u,v,\omega$, integration in $\alpha$ over a full period
removes the first translation. The second translation depends only
on $v$ within the fixed block. We can bound integration over the
bounded $\omega$ interval by a bounded number of full periods.
Periodicity survives the maximum in $I$ since each $h$ is integral.

Finally $du\,dv=(d_0^2/L)\,dU\,dV$. The original area in
$(u,\omega)$ is $\asymp Kd_0^2$ and the length of the $U$ interval is
$\asymp Y$. Thus each $v$ interval contributes the factor
\[
 \frac{(d_0^2/L)Y}{Kd_0^2}=\frac{Y}{KL}\asymp d_0
\]
in the normalized integral. There are $O(d_0^{-1})$ such intervals,
so taking a supremum in $\bar v$ costs no power. Apply Minkowski's
inequality to the modes and allow $O(\log^2(2+P))$ for the two
completions. With
\[
 \frac{\sqrt{K/A_0}}{\sqrt{KL}}=\frac tL\asymp W^{-1}
\]
this gives \eqref{eq:transfer} and completes the proof of
Proposition~\ref{prop:transfer}.\hfill$\square$

\section{Freezing the pole and cone estimates on finite windows}\label{sec:windows}
We first replace the moving pole in \eqref{eq:moving} by a fixed pole
on each cell. At every stage the parent width $D$ and cell widths
$H_A,b$ satisfy
\begin{equation}\label{eq:freeze-scales}
 H_A=Y^{1-\kappa},\qquad Yb\le H_A,\qquad Yb^2D^4\ll1.
\end{equation}

\subsection{Freezing the pole}
Consider a parent of width $D$ centred at $S$ and a cell centred at
$(U_i,c)$ of widths $H_A=Y^{1-\kappa}$ and $b$ in $U,V$.
Here $D$ is an angular width, independent of the length parameter
in \eqref{eq:uniform}. Assume $Yb\le H_A$ and $Yb^2D^4\ll1$.
Write $d=S-c$ and $v'=V-c$. The change of variables in
\cite[(4.2)]{Hu} is
\begin{equation}\label{eq:freeze}
 A=\frac{Ud^3(d-4v')}{(d-v')^4},\qquad
 B=\frac{Uv'd^4}{(d-v')^4}.
\end{equation}
For some affine polynomial $P_1$ we have
\begin{equation}\label{eq:remainder}
 \frac{U}{s-V}-P_1(s)-\frac{A}{s-c}-\frac{B}{(s-c)^2}
 =\frac{U(v')^2(s-S)^4}{(d-v')^4(s-V)(s-c)^2}.
\end{equation}
In fact \eqref{eq:freeze} matches the second and third derivatives
at $S$. Subtract the constant and linear terms there. Clearing
denominators gives a polynomial of degree at most four vanishing to
order four at $S$. Evaluation at $V$ gives the displayed factor.
Continuity covers $V=c$.

Multiplication of $P_1(s)$ by $\lambda$ produces a linear form in
$\ell,h$, which translates the horizontal torus. In the variables
$\lambda,(s-S)/D$ the residual phase has bounded derivatives of
every fixed order by $Yb^2D^4\ll1$. We are led to sums
\begin{equation}\label{eq:frozen}
 G_P(\alpha,\omega,A,B)=\sum_{s\in P} a_{\ell h}
 e\left(\ell\alpha+h\omega+
          \lambda\left(\frac A{s-c}+\frac B{(s-c)^2}\right)\right)
\end{equation}
with fixed coefficients. Multiplication by $(s-c)^2$ takes the
four frequency functions $1,s,(s-c)^{-1},(s-c)^{-2}$ to a basis
of the polynomials of degree at most three.

Take nested grids with angular widths $\delta_0\asymp1$ and
$\delta_j$ as follows. Dyadic rounding is understood throughout.
\begin{equation}\label{eq:grid}
\begin{array}{c|ccc}
 j&1&2&3\\ \hline
 b_j & Y^{-1/2}&Y^{-1/6}&Y^{-\kappa}\\
 \delta_j\asymp(Yb_j)^{-1/3}
     &Y^{-1/6}&Y^{-5/18}&Y^{-(1-\kappa)/3}
\end{array}
\end{equation}
With $D=\delta_{j-1}$, the two size requirements above hold at
each step. Indeed, the three values of $Yb_j^2D^4$ are comparable
to $1$, $1$ and $Y^{-1/9-2\kappa}$, respectively. Write $B_j=\delta_{j-1}/\delta_j$ for the number of
children. We reserve $B$ without a subscript for the second vertical
coordinate in \eqref{eq:frozen}.

\subsection{Estimates on the prescribed grid}
Let $\cC$ be the rectangle centred at $(U_i,0)$ of widths comparable
to $H_A,Yb_j$. For a nonnegative function $f$ define
\[
 \cA_{\cC}(f)=\frac{1}{H_A Yb_j}
 \int_{\TT^2\times\RR^2} f(x,A,B)
 \Psi\left(\frac{A-U_i}{H_A},\frac{B}{Yb_j}\right)
 \dd x\dd A\dd B .
\]
Here $\Psi$ is a nonnegative Schwartz product weight, bounded below
on the required fixed box and with compactly supported Fourier
transform. In the quadratic version omit the $B$ coordinate,
use an interval of length $H_A$ with arbitrary centre, and a
one-dimensional weight with these properties. In that version any
fixed $B$ phase is part of the coefficients. Take $\Psi(y)=\prod_i|g(y_i/C)|^2$ with $\widehat g\in C_c^\infty$, $g(0)\ne0$ and $C$ large enough for the fixed enlargements used below.

For a cap $I$ of width $\delta$ and centre $s_I$, write $G_I$
for the restriction of \eqref{eq:frozen} to $I$. We will use the
modes
\begin{equation}\label{eq:modes}
 e_{\nu,I}(\lambda,s)=
 e\left(\frac{\nu_1\lambda+\nu_2(s-s_I)/\delta}{P_0}\right),
 \qquad \nu\in\ZZ^2 ,
\end{equation}
where $P_0$ is a fixed sufficiently large period. They occur when
passing between the moving and frozen phases. The estimates on the
frozen sums themselves use only the zero mode.

\begin{proposition}[Cone estimates on finite windows]\label{prop:windows}
Let $G_P$ have fixed coefficients of modulus at most one. Use the
cubic phase of \eqref{eq:frozen} on the grids \eqref{eq:grid}, or
the quadratic phase with $B=0$ on a parent of width $D$.
Write $B_*=D/\delta$ and let $I$ run through its children.
Denote normalized integration over $\TT^2\times\cC$ by $\av_{\cC}$.
Uniformly in the centres and admissible scales, we have
\begin{align}
 \av_{\cC}|G_P|^q
 &\lesssim B_*^{q/2-2}\cA_{\cC}
   \left(\left(\sum_I |G_I|^{q/2}\right)^2\right),
   \label{eq:mixed}\\
 \big(\av_{\cC}|G_P|^q\big)^{2/q}
 &\lesssim \sum_I\cA_{\cC}\big(|G_I|^q\big)^{2/q}.
   \label{eq:squares}
\end{align}
For \eqref{eq:mixed} the orders are $q=6,8$ in the cubic case and
$q=4$ at $\delta\asymp H_A^{-1/2}$ in the quadratic case.
For \eqref{eq:squares} they are $q=8$ in the cubic case and $q=4,6$
at $H_A^{-1/2}\lesssim\delta\le D$ in the quadratic case.
The estimates also hold on fixed comparable enlargements of the
windows and for equally spaced grids.
\end{proposition}

\subsection{Euclidean estimates}
We now prove Proposition~\ref{prop:windows}. In this proof $d=3$ or $2$ according to the degree of the cone.
Put
\[
 v_d(r)=(1,r,r^2/2!,\ldots,r^d/d!),\qquad R=\tau^{-d}.
\]
Take the moment curve in $\RR^{d+1}$ with derivative $v_d$.
For a Schwartz function $F$ with Fourier support in the thickened
cone of \cite[(2.5)]{GMO}, Gan, Maldague and Oh
\cite[Theorem 5.3]{GMO} give
\[
 \int_{\RR^{d+1}} |F|^q
 \ll_\eps R^\eps\tau^{-(q/2-2)}
 \int_{\RR^{d+1}}\left(\sum_\theta |F_\theta|^{q/2}\right)^2 .
\]
Here $4\le q\le(d+1)^2-(d+1)-2$, and the projections come from
a smooth partition of unity subordinate to the plates in
\cite[(2.6)]{GMO}. For functions $F_I$ with individual Fourier
supports on the conical plates of Ko, Lee and Oh, we also have
\[
 \left\|\sum_I F_I\right\|_{L^q(\RR^{d+1})}^2
 \ll_\eps \tau^{-\eps}\sum_I\|F_I\|_{L^q(\RR^{d+1})}^2,
 \quad 2\le q\le d(d+1),
\]
by \cite[Corollary 2.13]{KLO}. These two ranges contain all the
orders in the assertion. We take the losses with a sufficiently
small exponent throughout.

\subsection{Retaining the given children}
Group the children by their indices modulo an integer $M$ chosen
below. When $B_*\le16M$ the triangle and Cauchy inequalities suffice,
using just the diagonal on the right of \eqref{eq:mixed}. Here and
below $M\lesssim1$, so any fixed power of $M$ is admissible.
For $B_*>16M$ fix one group and set
\[
 \tau=\frac{M\delta}{4D},\qquad r=r_0+\frac{s-S}{4D}.
\]
Consecutive centres in this group are $M\delta$ apart. Choose
$|r_0-1/2|\le\tau$ so that all transformed centres $r_I$ lie in
$\tau\ZZ$. Then $1/4<r<3/4$, and $|r-r_I|\le\tau/(2M)$ on $I$.
For a truncated edge interval use the original centre and set the
missing coefficients equal to zero.

With horizontal coordinates $X=(L(\alpha+\bar v\omega),Ld_0\omega)$
the frequency vector is
\[
 \xi=\lambda\big(1,s,(s-c)^{-1},\ldots,(s-c)^{-(d-1)}\big).
\]
There is an invertible linear map $\mathcal L$ such that
\[
 \mathcal L\xi=\rho v_d(r),\qquad
 \rho=\frac{C\lambda}{(s-c)^{d-1}},\qquad
 \|\mathcal L\|\ll D^{-d},
\]
where $C\asymp1$ is a radial normalization. Indeed multiplication of
the entries of $\xi/\lambda$ by $(s-c)^{d-1}$ gives a basis of the
polynomials of degree at most $d$. Its inverse change of basis is
uniformly bounded for bounded $c$. The coefficients of $r^j/j!$ as
a polynomial in $s$ are $O(D^{-j})$.

We may assume $\delta$ is sufficiently small, since otherwise
$B_*=O(1)$. Subdivide the group by placing the centres $s_I$ in a
fixed finite collection of disjoint short intervals, keeping each
child intact. Take a fixed finite smooth partition
$\sum_a\chi_a(\lambda)=1$ on the radial range. As $s-c\asymp1$,
these choices can be made independently of the cell so that, for
each $c$, the ratio of the largest to the smallest $\rho$ in each
piece is at most $3/2$. Adjust $C$ on that piece to put $\rho$
in a compact subinterval of $(1/2,1)$ for \cite{GMO}, or of $(1,2)$
for \cite{KLO}. Write $G_I^{(a)}$ for the sum with the radial
factor $\chi_a$.

\subsection{Localization and the plate projections}
Let $y=(A,B)$, $H=\operatorname{diag}(H_A,Yb_j)$ and let $y_0$
be the centre of $\cC$. In the quadratic case keep only $A$ and
$H_A$. Denote the smallest diagonal entry of $H$ by $H_{\min}$.
Fix a nonzero Schwartz function $\phi$ on $\RR^2$ with Fourier
support in the unit ball, and write $B_0$ for a radius containing
the support of $\widehat\Psi$. For $Z\ge H_{\min}$ set
\[
 F_I(X,y)=\phi(X/Z)\Psi\big(H^{-1}(y-y_0)\big)
                   G_I^{(a)}(X,y),\qquad F=\sum_I F_I ,
\]
where $I$ ranges over the current piece. The Fourier support after
applying $\mathcal L$ lies within distance
\[
 C_1D^{-d}(Z^{-1}+B_0H_{\min}^{-1})
 \le C_2(1+B_0)(4/M)^d\tau^d
       \max(1,H_{\min}^{-1}\delta^{-d})
\]
of the transformed frequencies. Choose $\eps_0>0$ sufficiently small
and then a fixed integer $M_0\ge64$ sufficiently large. In the cubic
case $H_{\min}^{-1}\asymp\delta^3$ and we take $M=M_0$. In the
quadratic case use
\[
 M=M_0\max(1,\lceil H_A^{-1/2}/\delta\rceil).
\]
Then $M\lesssim1$ and the distance is at most $\eps_0\tau^d$ in
both cases.

For a frequency $\zeta$ in the transformed support of $F_I$ let
$u=\zeta_1/\zeta_0$, numbering coordinates from zero. Since
$\zeta_0$ is bounded away from zero, triangular elimination gives
\[
 \begin{gathered}
 |u-r_I|<\tau/8,\qquad
 \zeta=\zeta_0v_d(u)+\sum_{k=2}^d E_kv_d^{(k)}(u),\\
 |E_k|\ll\eps_0\tau^d<\tau^k/10 .
 \end{gathered}
\]
For \cite{GMO} choose a smooth angular partition with the $j$th
factor equal to one for $|u-j\tau|\le\tau/8$ and zero for
$|u-j\tau|\ge3\tau/4$. For example, normalize the translates of a
nonnegative smooth function positive on $[-1/2,1/2]$ and supported
in $(-3/4,3/4)$ by their sum at scale $\tau$. The $j$th factor
uses the plate with parameter $s_\theta=(j-1)\tau$ in
\cite[(2.6)]{GMO}. Use a common smooth cutoff in $\zeta_0,u$ and
$E_k/\tau^k$, equal to one on the relevant supports and supported
where $1/2<\zeta_0<1$, $0<u<1$ and $|E_k|<\tau^k$. Multiply the
angular partition by this cutoff and an original subordinate
partition by its complement, then add. This gives a partition on the
whole cone. The new multipliers have uniform derivative bounds in
the basis $\{\tau^k v_d^{(k)}(j\tau)\}_{0\le k\le d}$. Indeed,
Taylor expansion expresses $(u-j\tau)/\tau$ and $E_k/\tau^k$
as fixed rational functions of these coordinates with denominators
that are powers of $\zeta_0$. Thus each nonzero projection of $F$
selects exactly one full $F_I$.

For \cite{KLO} expand instead at $r_I$. After division by $\zeta_0$,
the coefficient of the $k$th derivative of the moment curve in
$\RR^d$ has modulus at most $\tau^k$ for $1\le k\le d$. This follows
by expanding $v_d$ and its derivatives at $r_I$, since
$|u-r_I|<\tau/8$ and $|E_k|\ll\eps_0\tau^d$. Extend the centres to a
maximal $\tau$-separated set in the parameter interval, assigning
zero functions to the additional centres. The required covering
condition follows from maximality.

\subsection{Passage to the torus}
In both inequalities the linear change of variables contributes the
same Jacobian on the two sides. Divide by $Z^2|\det H|$, or its
$2/q$th power in the square sum, and let $Z$ tend to infinity.
For a continuous periodic function $f$ with period lattice $\Lambda$
and probability Haar measure $\mu_\Lambda$ we use
\[
 \lim_{Z\to\infty} Z^{-2}\!\int_{\RR^2}|\phi(X/Z)|^q f(X)\,dX
 =\|\phi\|_q^q\int_{\RR^2/\Lambda} f\,d\mu_\Lambda .
\]
This follows first for characters by Fourier transformation and then
by uniform approximation. Dominated convergence applies to the
vertical integral since the sums are finite. The original horizontal
variables consequently have probability Haar measure on $\TT^2$.
Use the positive lower bound for $\Psi$ on the window on the left,
and $\Psi^q\le\|\Psi\|_\infty^{q-1}\Psi$ on the right. This gives
the stated weighted averages, with
$\tau^{-(q/2-2)}\ll B_*^{q/2-2}$ in the mixed estimate.

Finally, expand $\chi_a$ on the fixed period $P_0$. Then
\[
 G_I^{(a)}(\alpha,\omega,y)
 =\sum_{m\in\ZZ} c_{a,m}
      G_I\big(\alpha+m/(LP_0),\omega,y\big),\qquad
 |c_{a,m}|\ll(1+|m|)^{-500}.
\]
Let $\mu$ be the positive measure defining $\cA_{\cC}$. The mixed
expression is the $q$th power of a vector-valued norm,
\[
 \int\left(\sum_I|G_I^{(a)}|^{q/2}\right)^2d\mu
 =\big\|(G_I^{(a)})_I\big\|_{L^q(\mu;\ell^{q/2})}^q .
\]
Each translation is common to all the children and preserves $\mu$.
The triangle inequality bounds this norm by the corresponding norm
of $(G_I)_I$ times $\sum_m|c_{a,m}|$. The same argument applies to
$\ell^2_I(L^q(\mu))$ for \eqref{eq:squares}. Extending the sums on
the right to all the children can only increase them. Combining the
pieces on the left by the triangle inequality costs at most a fixed
power of $M$, absorbed in $\lesssim$. This proves both estimates.\hfill$\square$

\subsection{Returning to the moving phase}\label{sec:return}
We record the reassembly step used below. The Jacobian in
\eqref{eq:freeze} is $U(d/(d-v'))^8\asymp Y$. The identity
$B/A=v'd/(d-4v')$ gives a local inverse on the branch near $v'=0$. Since
$A/U=1+O((v')^2)$, the inverse image of $Y^\eta\cC$ satisfies
\begin{equation}\label{eq:overlap}
 |V-c|\ll Y^\eta b_j,\quad
 |U-U_i|\ll Y^{2\eta}H_A,\quad
 dA\,dB\asymp Y\,dU\,dV .
\end{equation}
The inverse images have multiplicity $O(Y^{3\eta})$ and lie in a
fixed slightly enlarged rectangle, since $\eta\ll\kappa$.
The weight outside $Y^\eta\cC$ has negligible integral even after
multiplication by the polynomial bounds for the sums. In the range
where these estimates are used, $T$ is itself polynomial in $Y$.

Here is the precise order of summation. Denote the original cells
by $\cC^0\subset\cR$, where $\cR$ is the moving rectangle. For
a child $I$ fix the input weight and all modes already introduced.
For each $l\in\{4,6,8\}$ we obtain
\begin{equation}\label{eq:reassemble}
 \sum_{\cC^0}\frac{|\cC^0|}{|\cR|}\cA_{\cC}(|G_I|^l)
 \lesssim \sup_{a'}\av_{\TT^2\times\cR'} |S_{I,a'}|^l
          +O(Y^{-100}).
\end{equation}
Here $\cR'$ is the enlarged rectangle. The allowed weights on the
right are the original weights times normalized smooth factors on
$I$, with the same arithmetic and interval restrictions.

For a weight $a$ on $P$ put
\[
 a_{\nu,P}=\frac{a\,e_{\nu,P}}{C(1+|\nu|)^{40}},\qquad
 \xi_\nu=(1+|\nu|)^{-180}.
\]
The constant $C$ is chosen so that a normalized $C^{40}$ bound
on each direct child is preserved. Restriction to a smaller cap only
decreases the factors from angular differentiation. We keep all
interval and arithmetic cuts in the summation range.

Let $E$ be the right side of \eqref{eq:remainder}. Insert a fixed
smooth cutoff in the normalized variables $\lambda,(s-S)/D$ within
a slightly larger box on which $s-c,s-V\asymp1$. Expand
$e(\pm\lambda E)$ times this cutoff in these two variables.
On the original cell the derivatives of $\lambda E$ of each fixed
order are bounded by $Yb_j^2D^4\ll1$ up to a constant. On the
inverse image of the dilated window they are $O(Y^{2\eta})$.
Integration by parts gives a bound
$O_N(Y^{O_N(\eta)}(1+|\nu|)^{-N})$ for each coefficient. This
expansion requires no differentiation of $a$.

Use subscripts to display the amplitude. Taking $N=500$ and applying
the weighted power mean inequality, we may use the common sequence
$\xi_\nu$, since $500-40l\ge180$. Translate the horizontal torus
to remove $\lambda P_1$ and make the change \eqref{eq:freeze}.
It follows that
\[
 \av_{\TT^2\times\cC^0}|S_{P,a}|^l
 \ll Y^{O(\eta)}\sum_{\nu\in\ZZ^2}\xi_\nu
       \av_{\cC}|G_{P,a_{\nu,P}}|^l .
\]
Here $\cC$ is chosen large enough to contain the image of $\cC^0$
and $Y|\cC^0|\asymp H_A Yb_j$. Proposition~\ref{prop:windows}
applies to each fixed mode.

In the reverse direction fix the previous modes and a weight $a_0$
on $I$. Expand $e(-\lambda E)$ using the normalized coordinates
of $I$. Put $a_{\mu,I}'=a_0e_{\mu,I}/(C(1+|\mu|)^{40})$.
Denote the local inverse image of $Y^\eta\cC$ by
$\Omega_{\cC^0}$. Dropping the rapidly decreasing tail, using
$\Psi\ll1$ and applying \eqref{eq:overlap}, we obtain
\[
 \begin{aligned}
 \frac{|\cC^0|}{|\cR|}\cA_{\cC}(|G_{I,a_0}|^l)
 &\ll \frac{Y^{O(\eta)}}{|\cR|}
       \sum_{\mu\in\ZZ^2}\xi_\mu
       \int_{\TT^2\times\Omega_{\cC^0}}
          |S_{I,a_{\mu,I}'}|^l\,dx\,dU\,dV\\
 &\quad +O\!\left(\frac{|\cC^0|}{|\cR|}Y^{-100}\right).
 \end{aligned}
\]
The weight $a_{\mu,I}'$ is independent of the original cell. Since
\[
 \sum_{\cC^0}\mathbf1_{\Omega_{\cC^0}}
 \ll Y^{3\eta}\mathbf1_{\cR'},\qquad \sum_\mu\xi_\mu<\infty,
\]
we sum over cells before taking the supremum over fixed weights,
which proves \eqref{eq:reassemble}. For a $2+(q-2)$ mixed product,
we first exclude the inadmissible differences by integrating against
the full vertical weight. After bounding the remaining coefficients
we apply the reverse estimate to the moment of order $q-2$.

\section{The fourth moment on a single cap}\label{sec:quartic}

The fourth moment will enter the argument at two different widths.
We prove a bound uniform in the centre of the cap and in the translate
of the vertical interval. The proof uses the three-dimensional part
of Proposition~\ref{prop:windows}. The arithmetic point is that a short
primitive direction admits few multiples \emph{realized by a pair of
separated caps}.

Let $J$ be an interval of length $D$ in the fixed angular range, and
suppose that $s-c\asymp 1$ throughout $J$. Write
\[
 G_J(\alpha,\omega,A)=
 \sum_{\substack{\ell\asymp L,\ h\in\mathbb Z\\s\in J}}
 a_{\ell h}\,e\left(\ell\alpha+h\omega+
                    \frac{\lambda A}{s-c}\right),
\]
where $s=(h/\ell-\bar v)/d_0$ and $\lambda=\ell/L$.
Throughout this section $|a_{\ell h}|\le 1$ and the coefficients are
fixed during the integration. Denote by $\mathcal M_4(G_J)$ the
integral of $|G_J|^4$ over the two horizontal circles and an arbitrary
interval of length $H_A$ in $A$, with probability measure. Put
\[
 \sigma=H_A^{-1/2},\qquad M=W^2D,\qquad R_\sigma=W^2\sigma,
 \qquad B_0=D/\sigma .
\]
We assume $\sigma\le D\le1$. If $v_0$ is the positive denominator of
$h/\ell$ in lowest terms, set $g(\ell,h)=L/v_0$.

\begin{proposition}\label{prop:fourth}
Let $G_{J,g}$ denote the
restriction of $G_J$ to $g\le g(\ell,h)<2g$, where $g\ll\sqrt M$.
Then
\begin{equation}\label{eq:quartic-dyadic}
 \mathcal M_4(G_{J,g})\lesssim
 \begin{cases}
 (M/g)^2(1+R_\sigma/B_0),&g\le\sqrt{R_\sigma},\\
 M^2/g,&g>\sqrt{R_\sigma}.
 \end{cases}
\end{equation}
In particular, if the coefficients vanish outside
$g(\ell,h)\ll\sqrt M$, then
\begin{equation}\label{eq:quartic-all}
 \mathcal M_4(G_J)\lesssim M^2\left(1+\frac{W^2}{H_A D}\right).
\end{equation}
Both bounds hold with an additional phase
$\lambda B/(s-c)^2$ for each fixed $B$.
\end{proposition}

\begin{proof}
Each ray in the dyadic group contains $O(g)$ points. Two distinct
rays are separated in $s$ by at least a constant times
$g^2/(L^2d_0)\asymp g^2/W^2$, by the determinant of their primitive
integer vectors. In particular, there are $O(M/g^2)$ rays in $J$.
We may assume $g\gg1$, as follows from $\ell\asymp L$ on any
nonempty group.

Partition $J$ into intervals of a common length comparable to
$\sigma$, using $\lceil B_0\rceil$ intervals. We write $\sigma$ for
the mesh in the counting argument, with a change of absolute
constants. When $g>\sqrt{R_\sigma}$ each interval meets $O(1)$ rays.
At each height, horizontal orthogonality and the trivial supremum
bound give a fourth moment $O(g^3)$ on such an interval. The
$\ell^2 L^4$ estimate of Proposition~\ref{prop:windows} gives
$\mathcal M_4(G_{J,g})\lesssim (M/g^2)^2g^3$, as required.

Suppose now that $g\le\sqrt{R_\sigma}$. Each interval contains
$O(R_\sigma/g)$ points. Apply the zero-mode form of
\eqref{eq:mixed} in dimension three at $q=4$. It suffices to sum
the weighted $2+2$ integrals over pairs of intervals. For equal or
neighbouring intervals the horizontal equations determine the fourth
point from the first three. Even allowing a bounded number of
neighbours on each side, the total contribution is
\[
 \ll B_0(R_\sigma/g)^3
 = (M/g)^2\frac{R_\sigma}{B_0g}.
\]

\smallskip
\noindent\emph{The strip for a separated pair.}
Let $u,v$ be the two centres with $v-u=k\sigma$, where $k$ exceeds a
fixed positive constant. The reverse ordering contributes the same
bound. Each interval contributes one positive and one negative
point. Horizontal integration forces the signed differences of the two
integer pairs to be $(a,b)$ and $(-a,-b)$. Put $r_u=\bar v+d_0u$
and define $r_v$ similarly. Both $b-r_u a$ and $b-r_v a$ are
$O(Ld_0\sigma)$, so $|a|\ll L/k$.

Write $\mathcal D(f)$ for the signed sum of $\lambda f(s)$ over
the four points. The horizontal equations give
$\mathcal D(1)=\mathcal D(s)=0$. If $A_0$ is the centre of the
vertical interval, the normalized weighted integral in $A$ contributes
the factor
\[
 e(A_0\Delta)\widehat\Psi(-H_A\Delta),\qquad
 \Delta=\mathcal D((s-c)^{-1}).
\]
Its modulus is bounded independently of $A_0$, and it vanishes
unless $|\Delta|\ll H_A^{-1}$. Thus the following count is uniform
both in the vertical translation and in the choice of bounded fixed
coefficients.
For $f(s)=(s-u)(s-v)/(s-c)$ the coefficient of $(s-c)^{-1}$
is $(c-u)(c-v)=O(1)$, so $\mathcal D(f)=O(\sigma^2)$.
Taylor expansion at the two centres gives
\[
 \frac{u-v}{Ld_0}
 \left(\frac{b-r_u a}{u-c}+\frac{b-r_v a}{v-c}\right)
 =O(\sigma^2).
\]
Consequently
\begin{equation}\label{eq:quartic-strip}
 |a|\ll L/k,\qquad |b-r_*a|\ll E,\qquad E=\frac{Ld_0\sigma}{k},
\end{equation}
where
\[
 r_*=\frac{r_u(v-c)+r_v(u-c)}{u+v-2c}.
\]
For fixed $k$ the centre of the strip varies monotonically, since
\[
 \frac{d r_*}{du}=2d_0\frac{(u-c)^2+(v-c)^2}{(u+v-2c)^2}
 \asymp d_0,\qquad v=u+k\sigma.
\]

\smallskip
\noindent\emph{The average number of differences.}
We average over the full grid of first intervals, assigning zero
when the second interval falls outside $J$. At any fixed position
there is at most one zero difference. Nonzero differences with $a=0$
contribute $O(E)\ll R_\sigma/k$. For $a\ne0$, write
\[
 (a,b)=m(a',b'),\qquad \gcd(a',b')=1,\quad a'>0.
\]
Group $a'$ into dyadic
intervals $a'\asymp V_1$. Then $1\le |m|\ll L/(kV_1)$.

First let $V_1\ge c_0/(Ld_0k\sigma)$, with $c_0>0$ a sufficiently
small fixed constant. The fractions $b'/a'$ have spacing
$\gg V_1^{-2}$. Since $r_*$ varies over an interval of length
$O(d_0D)$, there are
$O(1+d_0DV_1^2+EV_1)$ possible primitive directions. For each
direction and multiple, the fraction of grid positions satisfying
\eqref{eq:quartic-strip} is
\[
 \ll \frac{\sigma}{D}+\frac{E}{d_0D|m|V_1}.
\]
Summing over $m$ gives $\lesssim L\sigma/(kV_1D)$. The contribution of this dyadic block of directions is therefore bounded, up to a factor $T^\eps$, by
\[
 (1+d_0DV_1^2+EV_1)\frac{L\sigma}{kV_1 D}
 \ll \frac{R_\sigma}{B_0}+\frac{R_\sigma}{k^2}
     +\frac{R_\sigma}{B_0k^2}.
\]
Here the first bound uses the lower cutoff on $V_1$ and the second
uses $V_1\ll L/k$.

Now suppose $V_1<c_0/(Ld_0k\sigma)$. At a fixed position the
number of primitive directions is $O(1+EV_1)=O(1)$. To control
their multiples we use the four original points. Since the two
intervals are disjoint with a positive gap, at least one point
$P=(\ell,h)$ is not parallel to $(a',b')$. Its slope differs
from $r_*$ by $O(d_0k\sigma)$. Thus
\[
 1\le |\ell b'-h a'|
 \le \ell |b'-r_* a'|+a'|\ell r_*-h|
 \ll \frac{LE}{|m|}+V_1Ld_0k\sigma .
\]
Choosing $c_0$ sufficiently small gives $|m|\ll R_\sigma/k$.
This restriction on $m$ would be lost by counting all integers
in the strip before testing whether they arise from four points.

For every difference and fixed pair of intervals there are
$O((R_\sigma/g)^2)$ choices of the four points, since one endpoint
in each interval determines the other. After the dyadic summation
over $V_1$, the separated contribution $\mathcal E$ satisfies
\[
 \frac{\mathcal E}{(M/g)^2}\lesssim \frac{1}{B_0}\sum_{1\le k\ll B_0}
 \left(1+\frac{R_\sigma}{B_0}+\frac{R_\sigma}{k}\right)
 \lesssim 1+\frac{R_\sigma}{B_0}.
\]
This proves \eqref{eq:quartic-dyadic}. Summing the fourth roots
over the dyadic groups by Minkowski's inequality gives
\eqref{eq:quartic-all}, since $R_\sigma/B_0=W^2/(H_A D)$.
A fixed second vertical phase can be absorbed into the coefficients.
\end{proof}

\section{A pointwise bound on a quadratic cap}\label{sec:terminal}

On a short interval of slopes the moving reciprocal phase can be put
in quadratic form by a linear change of variables.  The lattice in
these variables can have an arbitrarily short vector.  We first
record two estimates that allow us to retain uniformity in the lattice
and in the direction of a difference.

\begin{lemma}\label{lem:cap-lattice}
Let $\Lambda\subset\mathbb R^2$ be a lattice of covolume one.
Denote the length of its shortest nonzero vector by $\lambda_1(\Lambda)$
and put $C=\max(1,\lambda_1(\Lambda)^{-1})$.
A disc of radius $R>0$ contains
$O(1+CR+R^2)$ points of $\Lambda$.  For a disc centred at the origin
the number of nonzero points is $O(CR+R^2)$, and the total number of
points is $\gg CR+R^2$ when $R\ge 1$.  The same estimates hold for
$\Lambda^*$ with the same $C$.
\end{lemma}

\begin{proof}
A shortest vector $w$ is primitive and has length $\asymp C^{-1}$.
Indeed, translating a disc of area greater than one and averaging
over a fundamental parallelogram gives a translate containing two
points, so $\lambda_1\ll 1$.  The lines $\det(w,v)=n$,
$n\in\mathbb Z$, are spaced $1/|w|$ apart, with spacing $|w|$ along
each line.  This gives the first estimate.  A nonzero point in the
centred disc requires $CR\gg 1$.  For the lower bound take multiples
of $w$ and also take differences from one point of a translate of the
disc of radius $R/2$ containing at least $\pi R^2/4$ points.
Finally, rotation by a right angle takes $\Lambda$ onto its dual.
\end{proof}

\begin{lemma}\label{lem:cap-hessian}
Let $b_0$ be supported in a fixed compact set in $\mathbb R^2$,
with bounded $C^6$ norm. Suppose that a real phase $\psi$ has bounded
$C^6$ norm in a fixed neighbourhood of that set and
$|\det\nabla^2\psi|\gg 1$ there. Uniformly for $M\ge 0$ and
$\zeta\in\mathbb R^2$,
\[
 \left|\int b_0(X)e(M\psi(X)-\zeta\cdot X)\,dX\right|
       \ll (1+M)^{-1}.
\]
\end{lemma}

\begin{proof}
Assume $M\ge 1$. On each of a bounded number of sufficiently small
balls, $\nabla\psi$ is bi-Lipschitz with uniform constants. This
follows by comparison with the Hessian at the centre, whose inverse
is bounded. Use a smooth partition on these balls. Put
$g=\nabla\psi-\zeta/M$. The part with $|g|\le 2M^{-1/2}$ has area
$O(M^{-1})$ on each ball. On a smooth dyadic piece $|g|\asymp R$
with $M^{-1/2}\le R\le 1$, the area is $O(R^2)$. Twice integrating
by parts with $g\cdot\nabla/(2\pi iM|g|^2)$ gives
$O(R^2(MR^2)^{-2})$, since each derivative of the cutoff costs
$O(R^{-1})$. The sum is $O(M^{-1})$. The range $|g|\gg1$ with a
fixed smooth cutoff costs $O(M^{-2})$ by the same integrations.
\end{proof}

\begin{lemma}\label{lem:cap-phase}
Put $f(x,y)=y^2/x$, let $\nu=(a,b)$ be a unit vector and set
\[
 \Phi_\sigma(X)=
 \frac{f(X+\sigma\nu/2)-f(X-\sigma\nu/2)}{\sigma}.
\]
Suppose that $b_0$ has bounded $C^{12}$ norm and is supported where
$x\asymp1$ and $|y|\ll1$. For sufficiently small $\sigma>0$,
$M\ge0$ and all $\zeta\in\mathbb R^2$ we have
\begin{equation}\label{eq:cap-osc}
 \left|\int b_0(X)e(M\Phi_\sigma(X)-\zeta\cdot X)\,dX\right|
 \ll\min\big\{(1+M)^{-1/2},(1+|\zeta|)^{-1}\big\}.
\end{equation}
For $|\zeta|\ge c_1(1+M)$, with a sufficiently large fixed $c_1$,
the integral is $O((1+|\zeta|)^{-6})$.
\end{lemma}

\begin{proof}
All fixed derivatives of $\Phi_\sigma$ are bounded on a fixed
neighbourhood of the support, by the integral formula for a first
difference. Six integrations by parts in the direction of $\zeta$
give the last assertion. We may now suppose $M\ge1$ and
$|\zeta|\le c_1(1+M)$, since the remaining case is immediate.

For $|a|$ smaller than a sufficiently small fixed constant the
limiting phase $2by/x-a(y/x)^2$ has Hessian determinant
$-4(b-ay/x)^2/x^4$ bounded away from zero in absolute value.
The $C^6$ error is $O(\sigma^2)$, so Lemma~\ref{lem:cap-hessian}
gives the stronger bound $O(M^{-1})$.

In the other case $|a|\gg1$. Use the shear $w=y-bx/a$, whose
matrix and inverse are bounded. The exact identity
\begin{equation}\label{eq:cap-shear}
 \Phi_\sigma(x,y)=\frac{b^2}{a}
        -\frac{a w^2}{x^2-a^2\sigma^2/4}
\end{equation}
is useful even when $M\sigma^2$ is large.  Write
$D_\sigma=x^2-a^2\sigma^2/4$. Direct differentiation gives
\[
 \det \nabla^2_{x,w}(w^2/D_\sigma)=-4w^2/D_\sigma^3.
\]
On a smooth dyadic piece $|w|\asymp R$ change variables to $w=Rv$.
The resulting amplitude has uniformly bounded derivatives in
$(x,v)$ after factoring out the Jacobian $R$.  The phase with
parameter $MR^2$ has nonlinear part $-av^2/D_\sigma$ and the
remaining linear phase is unrestricted. Lemma~\ref{lem:cap-hessian}
therefore bounds this piece by $O(R/(1+MR^2))$. Summing over
$R\ll 1$ gives $O(M^{-1/2})$.

It remains to gain $|\zeta|^{-1}$ when $|\zeta|\ge\sqrt M$.
Take $R_0=c_2|\zeta|/M$ with $c_2$ sufficiently small. The pieces
outside a smooth central cutoff $|w|\le 2R_0$ contribute
$O((MR_0)^{-1})$. On the central piece the transformed linear
frequency has length $\asymp|\zeta|$, whereas the nonlinear phase
has gradient $O(MR_0)$ and second derivatives $O(M)$. One
integration by parts in the direction of the transformed frequency
bounds this piece by
\[
 O\left(R_0\left(\frac{1}{R_0|\zeta|}
                   +\frac{M}{|\zeta|^2}\right)\right)
       =O(|\zeta|^{-1}).
\]
All constants are uniform in $\nu$ and $\sigma$.
\end{proof}

\begin{proposition}\label{prop:cap}
Let $I$ have centre $s_I$ and length $0<D\le1$. Write
\[
 \lambda=\ell/L,\qquad
 s=(h/\ell-\bar v)/d_0,\qquad
 H_0=L\sqrt{d_0D},\qquad F=YD^2.
\]
Suppose $U\asymp Y$, $|s-V|\asymp 1$ throughout $I$,
$H_0\ge1$, $1\le F\le H_0^3$ and $G\asymp H_0$.
Let $c$ be a compactly supported function of two variables with
$C^{40}$ norm at most one on a fixed rectangle with first coordinate
$\asymp1$. For intervals $I'\subset I$ and $E$ define
\[
 S=\sum_{\substack{\ell\ge1,\ h\in\mathbb Z,\ s\in I',\ \lambda\in E\\
                    L\gcd(\ell,h)/\ell\le G}}
 c\left(\lambda,\frac{s-s_I}{D}\right)
 e\left(\ell\alpha+h\omega+\frac{\lambda U}{s-V}\right).
\]
Uniformly in the intervals and in the two real horizontal variables,
\begin{equation}\label{eq:cap-saving}
 |S|\lesssim H_0^2/J,\qquad
 J=\min\{F^{1/4},H_0^{1/3},H_0/F^{1/3}\}.
\end{equation}
Here the original integer coordinates and the scale parameters are
bounded by fixed powers of $T$.
\end{proposition}

\begin{proof}
Set $A=s_I-V$, $r_I=\bar v+d_0s_I$, and
\[
 x_0=\lambda,\qquad y=\frac{h-r_I\ell}{Ld_0D},\qquad
 x=x_0+Dy/A .
\]
Then $x=x_0(s-V)/A\asymp1$, $|y|\ll1$, and
\begin{equation}\label{eq:cap-recip}
 \frac{\lambda U}{s-V}=\frac{Ux_0}{A}-\frac{UDy}{A^2}
                   +\frac{UD^2}{A^3}\frac{y^2}{x}.
\end{equation}
The map from $(\ell,h)$ to $v=H_0(x,y)$ has determinant one.
Write $\Lambda$ for its image lattice and let $C$ and $w$ be as
in Lemma~\ref{lem:cap-lattice}. The phase in \eqref{eq:cap-recip}
has nonlinear part $F_1 f(x,y)$ with $|F_1|\asymp F$. The amplitude
is $c(x_0,y/x_0)$, and we may insert a smooth cutoff to a fixed
compact set with $x,x_0\asymp1$, $|y|\ll1$, identically one on
the summation region.

To count the retained points, group them according to the dyadic
size $g$ of $L\gcd(\ell,h)/\ell$. The slopes $h/\ell$ in one
group have reduced denominators $\asymp L/g$ and occupy an interval
of length $d_0 D$. Distinct slopes differ by $\gg g^2/L^2$, and
each slope occurs $O(g)$ times. Summing $O(g+H_0^2/g)$ over
$1\ll g\ll H_0$ gives $O(H_0^2)$ points. Hence we may take $J$ larger
than a sufficiently large constant.

\smallskip
\noindent\textit{Lattices with $C>H_0/J^2$.}
On the row $\det(w,v)=n$ we have $|n|\ll H_0/C$.
The row $n=0$ is a single line through the origin and contributes
$O(G)$. For $n\ne0$ the integer $\gcd(\ell,h)$ divides $n$, since
$w$ comes from a primitive integer vector under a determinant-one
map. As $C>H_0/J^2\ge H_0^{1/3}$, the nonzero rows automatically
satisfy the cutoff on the gcd for sufficiently large $H_0$.

On such a row write $v=v_0+jw$. The interval cuts are intersections
of linear half-planes in the original coordinates, so they restrict
$j$ to an interval. The amplitude has bounded total variation there.
In fact its support lies on a segment of length $O(H_0C)$ in $j$,
and its derivative is $O((H_0C)^{-1})$. We have
\[
 \left|\frac{d^2}{dj^2}F_1 f\big((v_0+jw)/H_0\big)\right|
   =\frac{2|F_1| n^2}{H_0^4 x^3}\asymp\frac{Fn^2}{H_0^4}.
\]
Enclose the support in the region given by fixed bounds
$x,x_0\asymp1$ and $|y|\ll1$. These linear restrictions intersect
the original cuts on the row in an interval of length $O(H_0C)$.
As the linear part of the phase does not affect its second
derivative, the test in \cite[Theorem~2.2]{GK} applies on every
subinterval with second derivative parameter comparable to
$Fn^2/H_0^4$. Partial summation now gives the bound per row
\[
 \ll 1+\frac{C\sqrt F\,|n|}{H_0}
            +\frac{H_0^2}{\sqrt F\,|n|}.
\]
Summing and dividing by $H_0^2$ gives
$\lesssim H_0^{-1}+\sqrt F/(H_0 C)+F^{-1/2}\ll J^{-1}$.
For the middle term we used $\sqrt F J^3\le H_0^2$, which follows
from $J^3\le H_0$ if $F\le H_0^2$ and from $J^3\le H_0^3/F$
otherwise.

\smallskip
\noindent\textit{Lattices with $C\le H_0/J^2$.}
First remove the gcd cutoff.  If $d=\gcd(\ell,h)$, then
$v\in d\Lambda$ is nonzero, so $d\ll H_0 C$. The number of points
restored is bounded by
\[
 \ll \sum_{G\ll d\ll H_0 C}
       \left(1+\frac{CH_0}{d}+\frac{H_0^2}{d^2}\right)
 \lesssim H_0 C+H_0^2/G\ll H_0^2/J.
\]
We complete the radial interval in $\ell$. Each angular endpoint
may be replaced on the finite enlarged support by a rational $p/q$
of polynomial height. For example, use the last admitted slope for
a nonempty upper cut, including equality. The resulting restriction
is a half-line in the integer $qh-p\ell$. On the range of each
integer label take a modulus larger than twice its span, of size
$T^{O(1)}$. The finite Fourier expansion of an interval modulo this
modulus has coefficient $\ell^1$ norm $O(\log(2T))$ by the
geometric sum formula. These completions introduce only linear
phases. It therefore suffices to bound
\[
 B=H_0^{-2}\left|\sum_{X\in H_0^{-1}\Lambda}
        b_0(X)e(F_1 f(X)+\xi\cdot X)\right|
\]
by $\lesssim J^{-1}$ for every $\xi$, where $b_0$ is the smooth
amplitude above.

Choose a sufficiently small constant $c_3>0$ and put
\[
 P=c_3\max\{J,H_0J^4/F\}.
\]
We have $c_3J\le P\le c_3H_0$ since $J^4\le F$. Average the sum
over translations by $v/H_0$, $v\in\Lambda$, $|v|\le P$. The
union of the translated supports contains $O(H_0^2)$ lattice points
by $C\le H_0$. Cauchy's inequality, followed by grouping the
ordered pairs of translations by their difference $u$, gives
\begin{equation}\label{eq:cap-diff}
 B^2\ll\frac{1}{P^2+CP}
   \left(1+\sum_{\substack{u\in\Lambda\\0<|u|\le2P}}B_u\right).
\end{equation}
Indeed each difference has multiplicity at most the number of
translations, which is $\asymp P^2+CP$. Here $B_u$ is the absolute
value of the correlation sum divided by $H_0^2$. Its midpoint lies
in a translate of $H_0^{-1}\Lambda$, and its phase up to a constant
is $M\Phi_\sigma$ with
\[
 \sigma=|u|/H_0,\qquad \nu=u/|u|,\qquad M=|F_1|\sigma ,
\]
after conjugating if needed.  The amplitude is a product of two
translated smooth weights.  In particular the bounds of
Lemma~\ref{lem:cap-phase} are independent of the difference and of
the initial character.

Poisson summation on the translated lattice gives integrals at
frequencies $\zeta\in H_0\Lambda^*$ with factors of modulus one.
The zero frequency is $O(M^{-1/2})$.  The nonzero frequencies up to
radius $R$ number $O(CR/H_0+R^2/H_0^2)$ and have length
$\gg H_0/C\ge1$. Summing \eqref{eq:cap-osc} on dyadic annuli up to
$c_1(1+M)$ and using the sixth-power decay beyond this radius gives
\[
 B_u\lesssim M^{-1/2}+C/H_0+M/H_0^2 .
\]
Indeed, for $M\ge1$ a dyadic annulus of radius $R\ge1$
contributes $O(C/H_0+R/H_0^2)$ in the inner range.
Summation over $R\ll1+M$ costs at most a logarithm. The outer
annuli contribute $O(CR^{-5}/H_0+R^{-4}/H_0^2)$ each.
When $M<1$, the bound follows directly from the $O(H_0^2)$
points in the translated support.

By Lemma~\ref{lem:cap-lattice} and dyadic summation,
$\sum_{0<|u|\le2P}|u|^{-1/2}\ll P^{3/2}+CP^{1/2}$ on $\Lambda$.
Consequently \eqref{eq:cap-diff} yields
\[
 B^2\lesssim P^{-2}+(FP/H_0)^{-1/2}+C/H_0+FP/H_0^3
          \ll J^{-2}.
\]
For the last term use $FJ^3\le H_0^3$ and $J^6\le H_0^2$ in the
two alternatives defining $P$. The other terms follow respectively
from $P\gg J$, $FP/H_0\gg J^4$ and $C\le H_0/J^2$. This proves
\eqref{eq:cap-saving}.
\end{proof}

\section{Integer strips and shifted correlations}\label{sec:strip}

We now use a mixed product to isolate two endpoints on the first
cap. All assertions about its Fourier support are made before
restricting the vertical integral to a bounded set.

\begin{lemma}[A strip independent of the cell]\label{lem:strip}
Let $I,J$ be children of width $\delta$ with centres $u,v$ and
$v-u=k\delta$, $|k|\asymp K\gg1$. Here $K$ is a separation in grid
units. Put $r_I=\bar v+d_0u$ and write
\[
 Z_1=d_1/L,\qquad Z_2=(d_2-r_I d_1)/(Ld_0\delta).
\]
If the horizontal difference $d$ from $I$ contributes to
$\cA_{\cC}(|G_I|^2|G_J|^{q-2})$, $q=6$ or $8$, then
\begin{equation}\label{eq:strip}
 |Z_1|\ll K^{-2},\qquad
 |Z_2-kZ_1/3|\ll K^{-2}+\delta,\qquad |Z|\ll K^{-1}.
\end{equation}
The constants are uniform in the centre of the vertical cell.
\end{lemma}

\begin{proof}
As in \cite[\S8]{Hu}, let $\cD(f)$ be the signed sum of
$\lambda f(s)$ over a tuple in the expansion. The exact horizontal
equations and the two vertical Fourier supports imply
\[
 \cD(1)=\cD(s)=0,\qquad
 |\cD((s-c)^{-1})|+|\cD((s-c)^{-2})|\ll\delta^3 .
\]
In fact $H_A^{-1}\le(Yb_j)^{-1}\asymp\delta^3$. The number of
terms at $J$ can be four or six without changing the argument.

Let $D_1=v-u$, $r=(s-u)/D_1$ and $q_0=u-c$. The two functions
\begin{align*}
 P_0(s)&=\frac{q_0^2(1-3r^2+2r^3)+2q_0D_1r(1-r)^2}{(s-c)^2},\\
 P_1(s)&=\frac{q_0^2 D_1r(1-r)^2}{(s-c)^2}
\end{align*}
have double zeros at $v$, and their pairs of value and derivative
at $u$ are $(1,0)$ and $(0,1)$. Polynomial division bounds their
two non-affine coefficients by $O(|D_1|^{-3})$ and $O(|D_1|^{-2})$,
respectively. On the two caps their second derivatives are
$O(|D_1|^{-2})$ and $O(|D_1|^{-1})$. Taylor expansion at the two
centres, with $d=(\ell_+-\ell_-,h_+-h_-)$, therefore gives
\[
 |Z_1|\ll K^{-2},\qquad
 |\sigma|=|\lambda_+(s_+-u)-\lambda_-(s_--u)|
         =\delta |Z_2|\ll\delta/K .
\]
In particular $|s_+-s_-|\ll\delta/K$ since $\lambda_\pm\asymp1$.

Now take $P(s)=(s-v)^3/(s-c)^2$. Every term on $J$ is $O(\delta^3)$.
On $I$ the remainder after linearization at $u$ has size
$O(|D_1|\delta^2)$ and derivative $O(|D_1|\delta)$. In the signed
difference the two errors together are thus
\[
 \ll |Z_1||D_1|\delta^2+|s_+-s_-||D_1|\delta\ll\delta^3.
\]
We get $P(u)Z_1+P'(u)\sigma=O(\delta^3)$. Since $s-c$ stays positive
and comparable to one, $|P'(u)|\asymp |D_1|^2$, and
\[
 \frac{P(u)}{P'(u)}
 =\frac{(u-v)(u-c)}{3(u-c)-2(u-v)}
 =\frac{u-v}{3}+O(|D_1|^2).
\]
Division by $\delta P'(u)$ proves \eqref{eq:strip}. In particular,
the error incurred in dropping $c$ is
$O(|D_1|^2|Z_1|/\delta)=O(\delta)$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.90,>=stealth,font=\small]
\begin{scope}[xshift=-3.3cm]
 \draw[->] (-2.45,0)--(2.65,0) node[right] {$Z_1$};
 \draw[->] (0,-1.95)--(0,2.1) node[above] {$Z_2$};
 \fill[black!12] (-1.35,-1.86)--(1.35,1.38)--(1.35,1.86)--(-1.35,-1.38)--cycle;
 \draw[thin] (-1.35,-1.86)--(1.35,1.38)--(1.35,1.86)--(-1.35,-1.38)--cycle;
 \draw[dashed] (-1.62,-1.944)--(1.62,1.944);
 \draw[dotted] (1.35,0)--(1.35,1.38) (-1.35,0)--(-1.35,-1.38);
 \node at (1.35,-.28) {$K^{-2}$};
 \draw[->] (-1.1,1.38) node[left] {$Z_2=kZ_1/3$} -- (.74,.888);
 \node at (0,-2.55) {(a) Admissible differences};
\end{scope}
\begin{scope}[xshift=3.6cm]
 \draw[thin] (0,0) circle(1.92);
 \draw[thin,dashed] (0,0) circle(.96);
 \fill[black!12] (0,0)--(77:1.92) arc (77:103:1.92)--cycle;
 \fill[black!12] (0,0)--(257:1.92) arc (257:283:1.92)--cycle;
 \draw[->] (-2.2,0)--(2.4,0) node[right] {$w_1$};
 \draw[->] (0,-2.15)--(0,2.18) node[above] {$w_2$};
 \draw[->,thick] (0,0)--(.97,1.04) node[below] {$w$};
 \draw[->] (1.62,-1.54) node[right] {$2J$}--(1.10,-1.57);
 \draw[->] (-1.55,1.51) node[left] {$|w_1|\le\theta |w|$}--(-.18,1.47);
 \node at (0,-2.55) {(b) Directions of the second shift};
\end{scope}
\end{tikzpicture}
\caption{The two geometries used in the correlation estimate.
In (a) the normal width gains a factor of order $K^{-1}$ over the
vertical width. In (b) nearly vertical shifts are counted on the
full angular grid. The two panels use independent scales.}
\label{fig:strip}
\end{figure}

For the remainder of this section put
\[
 Q=(d_0\delta)^{-1/2},\quad H_0=L/Q,\quad C_I=\max(1,\lambda_1(\Lambda_I)^{-1}),
\]
\[
 \Lambda_I=\{(q/Q,Q(p-r_Iq))\mid(q,p)\in\ZZ^2\}.
\]
Then $H_0 Z\in\Lambda_I$. For $\rho\le|Z|<2\rho$ the number of
possible differences in \eqref{eq:strip} is at most
\begin{equation}\label{eq:stripcount}
 \ll 1+C_I H_0\rho+
 H_0^2\rho(K^{-2}+\delta)/K .
\end{equation}
Indeed the normal width is $O(H_0(K^{-2}+\delta)/K)$. For collinear
points use their spacing and the diameter. Otherwise triangulate the
convex hull using all its points. Each triangle has area at least
$1/2$ since the lattice has covolume one.

\begin{lemma}[A single transverse direction]\label{lem:single}
Let $G_I$ be as in \eqref{eq:frozen}, with $A\asymp Y$,
$|B|=o(Y)$, and restrict the sum to
$g(\ell,h)=L\gcd(\ell,h)/\ell\le G$, $1\le G\ll H_0$.
Allow an angular and a radial interval cut and a smooth weight
with $C^{40}$ norm at most one in $(\lambda,(s-u)/\delta)$.
Write $F=Y\delta^2$, $Z=\rho(a,b)$, $a^2+b^2=1$, $M=F\rho$.
For $\delta=o(1)$ and $0<\rho$ sufficiently small,
\begin{equation}\label{eq:single}
 \frac{|\widehat{|G_I|^2}(d)|}{H_0^2}
 \lesssim \min\left\{1,\ C_I^{1/2}
 \left[\left(\frac M{H_0^3}\right)^{1/4}
       +M^{-1/2}+H_0^{-1/2}\right]+G^{-1}\right\}.
\end{equation}
\end{lemma}

\begin{proof}
The elementary count of rays in the proof of
Proposition~\ref{prop:cap} gives $O(H_0^2)$ choices of one endpoint.
This suffices when $C=C_I\gg H_0$. Otherwise put
\[
 X=(x,y)=\left(\ell/L,(h-r_I\ell)/(Ld_0\delta)\right).
\]
The difference is a sum over $X\in H_0^{-1}\Lambda_I$ with endpoints
$X$ and $X+Z$. Complete the common-divisor restriction at both ends.
The normalized error, by Lemma~\ref{lem:cap-lattice}, is
\[
 \ll H_0^{-2}\sum_{G\ll m\ll CH_0}
        (1+CH_0/m+H_0^2/m^2)\lesssim G^{-1}+C/H_0 .
\]
Before completing the interval cuts at the two endpoints,
extend the smooth weights from the fixed normalized rectangle.
Map each coordinate interval affinely to $[0,1]$. Just to the
left of zero extend a function $b$ by
$\sum_{m=1}^{41}c_m b(-mx)$, where
\[
 \sum_{m=1}^{41} c_m(-m)^i=1,\qquad 0\le i\le40 .
\]
The Vandermonde determinant is nonzero, and the extension matches
all derivatives through order $40$. Do the same at the right
endpoint, apply this construction in both variables, and multiply
by a fixed smooth cutoff. The product of the two weights then
has uniformly bounded $C^{40}$ norm and compact support in
$x\asymp1$, $|y|\ll1$. Keep the interval indicators separate.

The integer shear $h\mapsto h-\lfloor\bar v\rfloor\ell$ preserves
the gcd and reduces the centre to its fractional part, so all
integer labels needed for completion have polynomial size in $T$.
Complete each cut by the finite linear characters used in the proof
of Proposition~\ref{prop:cap}. The resulting extra phase is linear.

Write $r=y/x$ and
$f(X)=x(A/(u-c+\delta r)+B/(u-c+\delta r)^2)$.
Modulo an affine function, $f(X)=Fx(\tau r^2/2+O_{C^{12}}(\delta))$,
where $\tau=2A/(Y(u-c)^3)+6B/(Y(u-c)^4)\asymp1$.
Choose a lattice vector $w$ with $|w|\asymp C$ and unit direction
$(c_1,d_1')$ satisfying $|ad_1'-bc_1|\ge1/2$. To see its existence,
extend a shortest vector to a basis and reduce the second vector
along the first. Both basis vectors have length $O(C)$. Rounding a
sufficiently large fixed multiple of $C(-b,a)$ in this basis gives
the required vector.

Let $B_0$ be the absolute value of one completed sum divided by
$H_0^2$. Average translates by $jw/H_0$, $1\le j\le J\le c_0H_0/C$.
Cauchy's inequality on the union of the supports gives
\[
 B_0^2\ll J^{-1}+J^{-1}\sum_{j=1}^J B_j ,
\]
where $B_j$ is the correspondingly normalized second difference sum.
By the integral formula for differences, its phase divided by
$P_j=Mj|w|/H_0$ is, up to a constant,
\[
 \tau\frac{(b-ar)(d_1'-c_1r)}{x}
       +O_{C^8}(\delta+\rho+c_0).
\]
For $Q_0=(b-ar)(d_1'-c_1r)/x$ we have
\[
 -x^6\det Q_0''=(ad_1'-bc_1)^2+
               3(ad_1'+bc_1-2ac_1r)^2\ge1/4.
\]
Choose $c_0$ and the upper bound for $\rho$ sufficiently small.
Poisson summation and Lemma~\ref{lem:cap-hessian} now give
$B_j\ll P_j^{-1}+C/H_0+P_j/H_0^2$. In detail, when $P_j\ge1$
there are $O(1+CP_j/H_0+P_j^2/H_0^2)$ dual frequencies of size
$O(P_j)$, each costing $O(P_j^{-1})$. Six integrations by parts
bound the remaining tail. For $P_j<1$ the trivial estimate suffices.
Hence
\[
 B_0^2\lesssim J^{-1}+\frac{H_0}{MCJ}+\frac C{H_0}
                       +\frac{MCJ}{H_0^3}.
\]
Take $J$ comparable to a small fixed multiple of
$\min(H_0/C,(H_0^3/(MC))^{1/2})$. If this quantity is bounded
the asserted bound follows trivially. Otherwise splitting at
$M=H_0C$ gives
$B_0\lesssim(MC/H_0^3)^{1/4}+(C/H_0)^{1/2}+M^{-1/2}$.
Including the completion error proves \eqref{eq:single}.
\end{proof}

\section{Averaging the directions of the shifts}\label{sec:directions}

There is a gain from averaging over a disc of lattice shifts when the
first difference is nearly vertical in the normalized coordinates.
A second shift almost parallel to the first one costs more in the
oscillatory integral. We estimate the frequency of these directions
on the full angular grid. The order of the uniform bound and the
angular average will be important.

Let $\mathcal I$ be the grid of intervals $I$ of width $\delta$ in a
fixed interval of length comparable to one. We include the empty caps
and write $\mathbb E_I$ for the uniform average over $\mathcal I$.
Put
\[
 r_I=\bar v+d_0s_I,\qquad
 Q=(d_0\delta)^{-1/2}=t/\sqrt{\delta},\qquad
 H_0=L/Q,\qquad F=Y\delta^2 .
\]
Here $Q$ denotes a local scale. For the coordinates
$x=\ell/L$, $y=(h-r_I\ell)/(Ld_0\delta)$ we have
$H_0(x,y)\in\Lambda_I$, where
\[
 \Lambda_I=\{(q/Q,Q(p-r_Iq))\mid (q,p)\in\mathbb Z^2\},
 \qquad C_I=\max(1,\lambda_1(\Lambda_I)^{-1}).
\]
We use the frozen sums $G_I$ of Lemma~\ref{lem:single}, with
$1\le G\ll H_0$ in the restriction $L\gcd(\ell,h)/\ell\le G$.
For a nonzero horizontal difference $d=(d_1,d_2)$ define
\[
 Z=\left(\frac{d_1}{L},\frac{d_2-r_Id_1}{Ld_0\delta}\right)
   =|Z|(a,b).
\]
Given a dyadic length $\rho$ and a separation parameter $K$, let
$\mathcal A_I(\rho;K)$ be the supremum of
\[
       H_0^{-2}\big|\widehat{|G_I|^2}(d)\big|
\]
over $\rho\le |Z|<2\rho$, $|a|\asymp K^{-1}$, $|b|\asymp 1$,
and over the allowed frozen parameters, interval cuts and normalized
smooth weights. The comparison constants in these conditions are
fixed. The Fourier coefficient is in the two horizontal variables.
An empty supremum is set equal to zero. This is an envelope for one
coefficient, with no summation over $d$.

\begin{proposition}\label{prop:direction}
Suppose that $K\to\infty$, $K\le\delta^{-1/2}$,
$0<\rho\ll K^{-1}$ and $1\le J=o(\min(H_0,Q))$.
Put $M=F\rho$. Then
\begin{equation}\label{eq:direction-bound}
\begin{split}
 \big(\mathbb E_I\mathcal A_I(\rho;K)^2\big)^{1/2}
 \lesssim (1+t)\bigg(&\frac1J+\left(\frac{H_0}{MJ}\right)^{1/2}
       +\left(\frac{1+K/J}{H_0}\right)^{1/2}\\
       &+\left(\frac{MJ}{H_0^3}\right)^{1/2}+\frac1G\bigg).
\end{split}
\end{equation}
\end{proposition}

\begin{proof}
\emph{Counting the directions.}
For $0<R\le 2J$ and $0<\theta\le1$ let $N_I(R,\theta)$ count
nonzero $w=(w_1,w_2)\in\Lambda_I$ with
$R/2<|w|\le R$ and $|w_1|\le R\theta$.
Since $2J=o(Q)$, a vector counted here has
$0<|q|\le R\theta Q$ and $|p-r_Iq|\le R/Q$.
For a given $q$ there are $O(1+d_0|q|)$ possible $p$, because the
centres $r_I$ range over an interval of length $O(d_0)$.
Their spacing is $Q^{-2}$, so each pair $(q,p)$ occurs at most
$O(1+RQ/|q|)$ times. Consequently
\begin{equation}\label{eq:direction-count}
 \mathbb E_I N_I(R,\theta)
 \ll \delta\sum_{1\le q\le R\theta Q}
          (1+d_0q)(1+RQ/q)
 \lesssim R^2\theta+t\sqrt\delta\, R .
\end{equation}
In the last step we used $\delta d_0 Q^2=1$ and
$\delta Q=t\sqrt\delta$.
The same estimate with $R=1/U$, $\theta=1$ holds for the entire
punctured disc of radius $1/U$ when $U>1$, since the proof used
only the upper bound on $|w|$. Also $C_I\le Q$ for $Q\ge1$.
It follows by dyadic summation that
\begin{equation}\label{eq:direction-shape}
 \mathbb P_I(C_I\ge U)\lesssim U^{-2}+t\sqrt\delta/U\quad (U>1),
 \qquad \mathbb E_I C_I^2\lesssim 1+t^2 .
\end{equation}

Write $(c_1,d_1')=w/|w|$ and set
$\eta_w=\max(K^{-1},|c_1|)$. On each shell put
\[
 S_I(R)=\sum_{\substack{w\in\Lambda_I\\R/2<|w|\le R}}
                    \eta_w^{-1}.
\]
Summing \eqref{eq:direction-count} in dyadic $\theta$ from $1/K$
to $1$, with weight $O(\theta^{-1})$, gives the first of the bounds
\begin{equation}\label{eq:direction-shell}
 \mathbb E_I S_I(R)\lesssim R^2+tR,\qquad
 S_I(R)\lesssim R^2+KC_IR .
\end{equation}
Here $K\sqrt\delta\le1$. For the second bound, the lattice points in
the rectangle $|w_1|\le R\theta$, $|w_2|\le R$ are either collinear,
in which case the number of nonzero points is $O(C_I R)$, or they
span a polygon of area $O(R^2\theta)$. In the latter case a
triangulation using all the points as vertices has at least half as
many triangles as points up to an absolute additive constant, and
every triangle has area at least $1/2$. This gives
$N_I(R,\theta)\ll C_I R+R^2\theta$, since the presence of any
nonzero point implies $C_I R\ge 1$. The same dyadic sum proves the
second bound in \eqref{eq:direction-shell}.

\emph{The second difference.}
We first work on a cap for which $C_I\le H_0$.
As in Lemma~\ref{lem:single}, complete the two endpoint restrictions
on the common divisor, with normalized error
$\lesssim G^{-1}+C_I/H_0$. Complete the interval cuts by finite
Fourier expansion. It suffices to treat each resulting arbitrary
linear character with a common bound, since the total cost is a
power of $\log T$.

For $X=(x,y)$ write $\Delta_v f(X)=f(X+v)-f(X)$.
The normalized sum left to estimate has phase $\Delta_Z f(X)$
up to an affine function, where, with $r=y/x$,
\[
 f(X)=x\left(\frac{A}{s_I-c+\delta r}
         +\frac{B}{(s_I-c+\delta r)^2}\right).
\]
Denote its absolute value after division by $H_0^2$ by $B_0$.
Averaging translates over $w\in\Lambda_I$, $|w|\le J$, and applying
Cauchy's inequality gives
\begin{equation}\label{eq:direction-vdc}
 B_0^2\ll J^{-2}\left(1+
          \sum_{\substack{w\in\Lambda_I\\0<|w|\le 2J}}B_w\right).
\end{equation}
Here $B_w$ is the absolute value of a sum on $H_0^{-1}\Lambda_I$
with the same normalization, smooth amplitude, and phase
$\Delta_{w/H_0}\Delta_Z f(X)$. The linear character has disappeared
up to a constant. Indeed the translated supports together contain
$O(H_0^2)$ points, by $C_I\le H_0$. The shift disc contains
$\gg J^2$ lattice points, as one sees by translating a disc of
radius $J/2$ to contain at least its area in lattice points and
subtracting one of them. Each difference occurs at most as many
times as there are shifts, which gives \eqref{eq:direction-vdc}.

We claim that for $P=F|Z||w|/H_0$ one has
\begin{equation}\label{eq:direction-poisson}
 B_w\ll \eta_w^{-1}
          \left(P^{-1}+C_I/H_0+P/H_0^2\right).
\end{equation}
The factor $\eta_w^{-1}$ is needed only for the oscillatory integral.
In what follows put $\eta=\eta_w$. Subtracting an affine function
from $f$, we may write it as $F x\chi(y/x)$. Direct differentiation
gives
\[
 \chi''(r)=\frac{2A}{Y(s_I-c+\delta r)^3}
                +\frac{6B}{Y(s_I-c+\delta r)^4}.
\]
Thus $\tau=\chi''(0)$ has modulus comparable to one since
$A\asymp Y$, $B=o(Y)$ and $|s_I-c|\asymp1$.
For bounded $r'$ the function $\chi''(r'/\eta)$ differs from
$\tau$ by $O(\delta/\eta)$ with the same bound for every fixed
number of derivatives in $r'$. In fact $\delta/\eta\le\delta K=o(1)$.

The fundamental theorem of calculus twice shows that the phase
divided by $P$ is exactly the average of
\[
 \frac{\chi''(r)}{x}(b-ar)(d_1'-c_1 r)
\]
at $X+uZ+v w/H_0$, $0\le u,v\le1$. In the coordinates $(x,y')$
with $y'=\eta y$ and $r'=y'/x$, this average is
\begin{equation}\label{eq:direction-rescale}
 \frac{\tau}{x}(b-\alpha r')(d_1'-\gamma r')
     +O\left(\rho+J/H_0+\delta/\eta\right),
 \qquad \alpha=a/\eta,\quad\gamma=c_1/\eta .
\end{equation}
The error holds with any fixed number of derivatives on each fixed
compact rectangle with $x\asymp1$. This follows from the preceding
formula for $\chi''$, the boundedness of $\alpha,\gamma$, and the
fact that both translations have size $O(\rho+J/H_0)$ in the new
coordinates.

For $g=(b-\alpha r')(d_1'-\gamma r')/x$ the determinant of the
Hessian satisfies
\[
 -x^6\det g''
  =(\alpha d_1'-b\gamma)^2
      +3(\alpha d_1'+b\gamma-2\alpha\gamma r')^2.
\]
If $\eta$ is smaller than a sufficiently small fixed constant,
$|b|$ and $|d_1'|$ are bounded below and
$\max(|\alpha|,|\gamma|)\gg1$. At $r'=0$ the sum on the right is
bounded below by $2((\alpha d_1')^2+(b\gamma)^2)$.
This lower bound persists, up to an absolute factor, on a fixed
neighbourhood of zero. The rescaled support lies in that
neighbourhood since $|r'|\ll\eta$. If $\eta$ exceeds the fixed
threshold then $|\gamma|=1$ and $\alpha=O(K^{-1})$, so the first
square suffices on the whole support. In either case we have uniform
nondegeneracy on a fixed neighbourhood of the rescaled support,
including the perturbation in \eqref{eq:direction-rescale}.

Apply Poisson summation on $H_0^{-1}\Lambda_I$. For $P\ge1$,
each integral at a frequency $\zeta\in H_0\Lambda_I^*$ is
$O((P\eta)^{-1})$. To see uniformity for small $\eta$, expand the
smooth amplitude by Fourier inversion in the original coordinates.
Its Fourier transform has bounded $L^1$ norm by the uniform
derivative and support bounds. Insert a smooth cutoff in the new
coordinates which is one on the rescaled support and lies in the
neighbourhood just described. There are two fixed choices of such a
cutoff, one for each range of $\eta$. Every Fourier mode contributes
only a linear term to the phase, so Lemma~\ref{lem:cap-hessian} gives
$O(P^{-1})$ for the integral in the new coordinates. The change of
variables costs $\eta^{-1}$. For $|\zeta|$ larger than a sufficiently
large multiple of $P$, integration by parts in the original variables
gives $O((1+|\zeta|)^{-6})$, since the unscaled normalized phase
has bounded derivatives there. The dual lattice is a rotation of
$\Lambda_I$ and the number of frequencies of modulus at most $R$
is $O(1+C_I R/H_0+R^2/H_0^2)$. Summing the estimates proves
\eqref{eq:direction-poisson}. For $P<1$ the original point count
already suffices.

\emph{Taking the angular average.}
For $R/2<|w|\le R$ we have $P\asymp MR/H_0$. Fix $I$.
Combining \eqref{eq:direction-vdc} and
\eqref{eq:direction-poisson} with the error from restoring the
omitted endpoints, we obtain
\[
\begin{aligned}
 \mathcal A_I(\rho;K)^2
 &\lesssim G^{-2}+\frac{C_I^2}{H_0^2}+J^{-2}\\
 &\quad +J^{-2}\sum_{R\le2J}^{\rm dyadic}
 S_I(R)\left(\frac{H_0}{MR}+\frac{C_I}{H_0}+\frac{MR}{H_0^3}\right).
\end{aligned}
\]
If $C_I>H_0$, counting the rays with the multiplicity cutoff in
place gives $\mathcal A_I\ll1$, so this bound still holds.
The right-hand side depends only on the grid, the scales and
$\Lambda_I$. It is uniform in the differences, the frozen parameters
and the smooth weights. In particular, we have already taken the
supremum before averaging over the caps. The radii start at $2J$
and decrease by factors of two. Since $C_I\le Q$, only $O(\log T)$
annuli contain nonzero lattice points. Averaging the bound gives
\[
\begin{split}
 \mathbb E_I\mathcal A_I(\rho;K)^2
 &\lesssim G^{-2}+\frac{\mathbb E_I C_I^2}{H_0^2}+J^{-2}\\
 &\quad+J^{-2}\sum_{R\le 2J}^{\rm dyadic}
 \left[
   \left(\frac{H_0}{MR}+\frac{MR}{H_0^3}\right)\mathbb E_I S_I(R)
        +\frac{\mathbb E_I(C_I S_I(R))}{H_0}
 \right].
\end{split}
\]
The first bound in \eqref{eq:direction-shell} handles the two terms
involving $M$. For the mixed term the second bound and
\eqref{eq:direction-shape} give
\[
 \mathbb E_I(C_I S_I(R))
    \lesssim (1+t)R^2+(1+t)^2 KR .
\]
Summing over $R$ and using $J\ge1$ proves
\[
 \mathbb E_I\mathcal A_I(\rho;K)^2
 \lesssim (1+t)^2
 \left[G^{-2}+J^{-2}+\frac{H_0}{MJ}
              +\frac{1+K/J}{H_0}+\frac{MJ}{H_0^3}\right].
\]
Taking the square root gives \eqref{eq:direction-bound}.
\end{proof}

\section{A recursive eighth-moment estimate}\label{sec:rec}

We combine the window estimates of Proposition~\ref{prop:windows}
with the bounds on single caps and shifted correlations. Write
\begin{equation}\label{eq:z}
 W\asymp Y^z,\qquad 143/500\le z\le39/116,\qquad
 (a_0,a_1,a_2,a_3)=(0,1/6,5/18,1/3).
\end{equation}
In the application of \eqref{eq:uniform} we take $z=4-5/(2p)$.
The comparison constants in \eqref{eq:z} account for rounding
the lengths and do not change the endpoints of the exponent range.
We suppress $O(\kappa)$ changes in powers of $Y$ when computing
exponents and use the grids in \eqref{eq:grid}. Put
\begin{equation}\label{eq:finescale}
 \begin{gathered}
 M_j=W^2\delta_j,\qquad D_f=\min(W^2/Y,\delta_3),\qquad
 P_f=W\sqrt{D_f},\\
 d=\max(1-2z,1/3),\qquad g=z-d/2 .
 \end{gathered}
\end{equation}
Thus $D_f=Y^{-d+O(\kappa)}$, $P_f=Y^{g+O(\kappa)}$ and
$g=\min(2z-1/2,z-1/6)$. Use a comparable dyadic width for $D_f$
so that every last cap has the same number of children. In this
section $g$ is an exponent, and $g(\ell,h)$ is the multiplicity
parameter defined in Section~\ref{sec:quartic}.

\begin{proposition}\label{prop:mainmoment}
For $S_{I,c}$ as in \eqref{eq:moving} and $z$ in \eqref{eq:z},
we have
\begin{equation}\label{eq:maximal}
 \sup_{\bar v,c}\left\|\sup_I |S_{I,c}|\right\|_{8,\#}
       \lesssim Wt\,Y^{G_{8,1}(z)/8},
\end{equation}
where $G_{8,1}$ is given by \eqref{eq:terminalpowers},
\eqref{eq:saving}, \eqref{eq:recurpowers} and Table~\ref{tab:u}.
In particular,
\begin{equation}\label{eq:right}
 G_{8,1}(39/116)=14280/63713 .
\end{equation}
\end{proposition}

\subsection{Normalized moments}
Let $m=\lfloor\bar v\rfloor$. The substitution
\[
  (\bar v,h,\alpha)\longmapsto
  (\bar v-m,h-m\ell,\alpha+m\omega)
\]
preserves $s$, the phase in \eqref{eq:moving}, $\gcd(\ell,h)$ and
horizontal Haar measure. Thus we may assume $0\le\bar v<1$.
In particular $|h|\ll L$, as needed for the polynomial bounds on
integer coordinates in Proposition~\ref{prop:cap}.

First restrict to $g(\ell,h)\le P_f$. For a parent $P$ of width
$\delta_{j-1}$ let
\begin{equation}\label{eq:Z}
 Z_{q,j}(P)=M_{j-1}^{-q/2}
  \sup_c\av_{\TT^2\times\cR_j}|S_{P,c}|^q,\qquad
 \cZ_{q,j}=\|Z_{q,j}\|_{\ell^{r_q}_\#},\quad
 (r_4,r_6,r_8)=(\infty,2,1).
\end{equation}
Put $\delta_4=D_f$. The rectangles $\cR_j$ increase slightly at
successive steps as in \eqref{eq:overlap}. Grid norms are taken with
respect to the uniform probability measure on all parents, including
those whose sums vanish.

For a grid width $\Delta$, let $\mathcal W_\Delta$ consist of
weights fixed throughout the physical rectangle. On each cap $I$
of this width we may independently choose a function with $C^{40}$
norm at most one in $(\lambda,(s-s_I)/\Delta)$ on a slightly
enlarged rectangle, and multiply it by a fixed interval cutoff
in each variable. The multiplicity constraint is imposed separately.
The supremum in \eqref{eq:Z} is over $\mathcal W_{\delta_j}$,
so the weight is smooth on each direct child apart from the two
cutoffs. For $j=4$ these children have width $D_f$.

If $\Delta'\le\Delta$ is a finer grid width, the change to the
smaller cap has linear part $\operatorname{diag}(1,\Delta'/\Delta)$
in these coordinates. Restriction therefore preserves the derivative
bounds. A Fourier mode of index $\nu$ on a cap of width at least
$\Delta$ costs at most $C(1+|\nu|)^{40}$ in these norms.
The bounds in Section~\ref{sec:return} absorb this cost
after taking up to eight powers. The normalized weights on the
children in \eqref{eq:reassemble} are admissible at the next step.

\subsection{The last cap}
Put $m_3=2z-1/3$ and $f_c=1-2d$. Then
\[
 4g/3\le f_c\le2g,\qquad 5g/3<z,\qquad 2z+a_2<1.
\]
These inequalities follow by splitting at $z=1/3$. On a fine cap of
width $D_f$, we have $H_0\asymp P_f$, $F=YD_f^2$ and
\[
 \frac F{P_f^2}=\frac{YD_f}{W^2}\ll 1,\qquad
 \frac F{P_f^{4/3}}=\frac{YD_f^{4/3}}{W^{4/3}}
 \asymp\min\{Y^{(4z-1)/3},Y^{5/9-4z/3+4\kappa/9}\}.
\]
Both exponents in the minimum have a positive lower bound, and $P_f$
grows as a positive power of $Y$. Thus $1\le F\le H_0^3$ for all
sufficiently large $Y$ and the parameter $J$ in
Proposition~\ref{prop:cap} satisfies $J\asymp P_f^{1/3}$. Its
pointwise bound is $\lesssim P_f^{5/3}$, uniformly on subintervals.
At fixed $V$, Proposition~\ref{prop:fourth} with $c=V$ applies to
the first vertical variable $U$, after subdivision into intervals
of length $H_A$. Its normalized fourth moment on a fine cap is
$\lesssim 1+W^2/(H_A D_f)$.

Multiplying the fourth moment by the square of the pointwise bound
and dividing by $P_f^6$ costs $P_f^{4/3}$ in the normalized sixth
moment. Since $d<1/2$ by a fixed margin,
the width $D_f$ is larger than $H_A^{-1/2}$.
The quadratic square sum \eqref{eq:squares} at $q=6$
passes this estimate to width $\delta_3$ with no further power in
the normalized moment. Indeed there are $\asymp M_3/P_f^2$ fine
caps, and the square of each unnormalized sixth norm carries a
factor $P_f^2$. In detail, write $R_f=1+W^2/(H_A D_f)$.
For a sum $S_P$ on a last cap the sixth moment satisfies
\[
 \av_{\TT^2\times\cR_4}|S_P|^6\lesssim \left(\frac{M_3}{P_f^2}\,P_f^2
             (R_fP_f^{4/3})^{1/3}\right)^3
 =M_3^3 R_fP_f^{4/3}.
\]
In each weighted integral, discard $|U-U_i|>Y^\eta H_A$ by rapid
decay. The remaining range has $U\asymp Y$ since $\eta<\kappa$.
The fourth moment bound is uniform on intervals of length $H_A$,
so summing over these intervals with the weight preserves the bound.
For the eighth moment multiply the sixth moment by the square of
the trivial sum of the fine cap bounds, $\lesssim M_3P_f^{-1/3}$
before squaring, and divide by the additional factor $M_3$.

Consequently $\cZ_{q,4}\lesssim Y^{G_{q,4}}$ with
\begin{equation}\label{eq:terminalpowers}
\begin{aligned}
 G_{4,4}&=\max(0,2z-2/3),\\
 G_{6,4}&=G_{4,4}+4g/3
     =\max\{4(2z-1/2)/3,10z/3-8/9\},\\
 G_{8,4}&=G_{6,4}+m_3-2g/3
     =\max\{m_3+2(2z-1/2)/3,14z/3-10/9\}.
\end{aligned}
\end{equation}
The fourth moment here also follows directly at width $\delta_3$.
At width $\delta_2$ Proposition~\ref{prop:fourth} gives $G_{4,3}=0$
since $2z+a_2<1$. These fourth moment bounds apply to arbitrary
bounded fixed coefficients subject to the ray cutoff.

\subsection{Near and separated children}
Fix $j\le3$, put $B_*=B_j$, $\delta=\delta_j$, $H_0\asymp\sqrt{M_j}$,
and choose a separation cutoff $K_*=Y^u<B_*$. Freeze the phase on
the parent and fix a normalized mode from Section~\ref{sec:return}.
Apply the zero-mode estimate \eqref{eq:mixed} to the resulting
frozen sum. Here $k$ denotes the difference of the two child
indices. For $|k|\le K_*$
bound a mixed product by the half-sum of the two $q$th powers.
For the other pairs use
\[
 x^{q/2}y^{q/2}\le\tfrac12(x^2y^{q-2}+x^{q-2}y^2),\qquad x,y\ge0.
\]
At $q=6$ this step precedes any expansion into Fourier coefficients.

For a separated pair $I,J=I+k$, let $C_d(A,B)$ and $T_d(A,B)$
be the horizontal Fourier coefficients of $|G_I|^2$ and
$|G_J|^{q-2}$, respectively. Write $d\mu_{\cC}$ for the weighted
vertical measure in $\cA_{\cC}$ and $\cD_{I,k}$ for the integer
differences satisfying \eqref{eq:strip}. Horizontal orthogonality
and the Fourier support of the full vertical weight give the identity
\[
 \cA_{\cC}(|G_I|^2|G_J|^{q-2})
 =\sum_{d\in\cD_{I,k}}\int_{\RR^2}
 C_d(A,B)T_{-d}(A,B)\,\dd\mu_{\cC}.
\]
Only terms whose full integrals vanish have been dropped. Each
remaining $C_d$ contains every pair of endpoints with difference
$d$. We may now discard the tails outside $Y^\eta\cC$, since the
finite sums have polynomial bounds and the weight decays rapidly.
In the remaining region $A\asymp Y$ and
$|B|\ll Y^{1+\eta-\kappa}$.

Let $D_{I,k}$ be the supremum of
$M_j^{-1}\sum_{d\in\cD_{I,k}}|C_d(A,B)|$ over this region, all
cells and all admissible normalized weights on $I$.
As $|T_{-d}|\le T_0$ and $T_0\ge0$, we may restore the full
vertical weight and obtain
\[
 \cA_{\cC}(|G_I|^2|G_J|^{q-2})
 \lesssim M_jD_{I,k}\cA_{\cC}(|G_J|^{q-2})+O(Y^{-100}).
\]
The bound $D_{I,k}$ is independent of the cell. The weight on $J$
is still the same in all cells for the fixed mode. Thus we can
apply \eqref{eq:reassemble} before taking the supremum in
\eqref{eq:Z}.

Dividing by $M_{j-1}^{q/2}$ changes the factor $B_*^{q/2-2}$ to
$B_*^{-2}$ after insertion of the child powers of $M_j$. We find
\begin{equation}\label{eq:nearfar}
\begin{aligned}
 Z_{q,j}(P)\lesssim{}&
 \frac{K_*}{B_*}\frac{1}{B_*}\sum_{I\subset P}Z_{q,j+1}(I)\\
 &+\frac1{B_*}\sum_{K_*<|k|\le B_*}\frac1{B_*}
     \sum_{I,I+k\subset P}D_{I,k}Z_{q-2,j+1}(I+k)+O(Y^{-90}).
\end{aligned}
\end{equation}
For fixed $k$ set the summand to zero unless $I$ and $I+k$
belong to the same parent. Write $\mathbb E_{I\subset P}$ for
the uniform average over the $B_*$ children of $P$. Then
\[
\begin{aligned}
 \left\|\mathbb E_{I\subset P}D_{I,k}Z_{4,j+1}(I+k)\right\|_{\ell^2_\#(P)}
 &\le (\mathbb E_I D_{I,k}^2)^{1/2}\cZ_{4,j+1},\\
 \mathbb E_P\mathbb E_{I\subset P}D_{I,k}Z_{6,j+1}(I+k)
 &\le (\mathbb E_I D_{I,k}^2)^{1/2}\cZ_{6,j+1}.
\end{aligned}
\]
The first line uses the supremum of the fourth moment, Jensen's
inequality and $\mathbb E_P\mathbb E_{I\subset P}=\mathbb E_I$.
The second follows from Cauchy's inequality since translation by
$k$ is a partial injection of the full grid. Set
\[
 \mathcal D_j=B_*^{-1}\sum_{K_*<|k|\le B_*}
        (\mathbb E_I D_{I,k}^2)^{1/2}.
\]
For $q=6,8$, taking the corresponding grid norm in
\eqref{eq:nearfar} now yields
\[
 \cZ_{q,j}\lesssim (K_*/B_*)\cZ_{q,j+1}
       +\mathcal D_j\cZ_{q-2,j+1}+O(Y^{-90}).
\]
Thus the direction estimate is applied to an average over the full
grid.

\subsection{The cost of a strip}
Write $a=a_j$, $b=a_j-a_{j-1}$, $h=z-a/2$, $f=1-2a$. Here and
in the next subsection, $h$ denotes the power of $Y$ in $H_0$.
Thus $F=Y^{f+O(\kappa)}$ and $B_*=Y^{b+O(\kappa)}$. Let
$J=Y^\ell$ with $0<\ell<\min(h,a/2)$. For $|k|\asymp K$ there
are $O(K)$ displacements. We include the factor $K/B_*$ from
\eqref{eq:nearfar} in every estimate below.

The constant and linear terms of \eqref{eq:stripcount}, including
the zero difference, cost $\lesssim(1+t)(1+H_0/B_*)$ in grid
$\ell^2$, by \eqref{eq:direction-shape}. For $K>\delta^{-1/2}$
we use $|Z|\ll K^{-1}$ and the trivial coefficient estimate.
The area term then costs
\[
 \lesssim H_0^2 B_*^{-1}(K^{-3}+\delta K^{-1})
 \ll H_0^2 B_*^{-1}\delta^{3/2}.
\]

For $K_*\le K\le\delta^{-1/2}$ we have $K^{-2}+\delta\ll K^{-2}$.
On $|Z|\asymp\rho\ge C_0K^{-2}$ for a sufficiently large constant
$C_0$, \eqref{eq:strip} implies $|Z_1|/|Z|\asymp K^{-1}$ and
$|Z_2|/|Z|\asymp1$. Denote by $D_{I,k}(\rho)$ the same supremum
as in $D_{I,k}$ with the sum restricted to
$\rho\le |Z|<2\rho$. Since $P_f\ll H_0$, the normalized
coefficients are bounded by the ray count. By \eqref{eq:stripcount},
\[
 D_{I,k}(\rho)
 \lesssim 1+C_IH_0\rho+
       H_0^2\rho K^{-3}\mathcal A_I(\rho;K).
\]
The first two terms use the trivial bound. Only
the area term requires \eqref{eq:direction-bound} with $G=P_f$.
Taking the grid $\ell^2_\#$ norm and multiplying by $K/B_*$
requires no second moment of $C_I\mathcal A_I(\rho;K)$.
The condition $J=o(\min(H_0,Q))$ follows from the strict margins
for $\ell$ below, as $Q=t/\sqrt\delta$ with $t\ge1$.
Each summand of \eqref{eq:direction-bound} multiplied by $\rho$ is increasing in $\rho$. Summing dyadic
shells therefore costs at most, up to a factor $T^\eps$,
\begin{equation}\label{eq:long}
  \frac{(1+t)H_0^2}{B_* K^3}
 \left[\frac1J+\left(\frac{H_0K}{FJ}\right)^{1/2}
 +\left(\frac{1+K/J}{H_0}\right)^{1/2}
 +\left(\frac{FJ}{KH_0^3}\right)^{1/2}+\frac1{P_f}\right].
\end{equation}
For $\rho<C_0K^{-2}$ use Lemma~\ref{lem:single} and
\eqref{eq:direction-shape}. Evaluating the increasing products at
$\rho\asymp K^{-2}$ gives the following bound up to the same factor
\begin{equation}\label{eq:short}
 \frac{(1+t)H_0^2}{B_* K^4}
 \left[\left(\frac F{K^2H_0^3}\right)^{1/4}
 +\frac{K}{\sqrt F}+H_0^{-1/2}+P_f^{-1}\right].
\end{equation}
Both expressions are largest at $K=K_*$ up to constants. In
particular the first summand of \eqref{eq:short} gains
$(3h-f+6u)/4$ relative to $H_0^2/(B_*K_*^3)$.

\subsection{The five recursive steps}
Take $\ell=(3h-f+u)/3$, balancing the first and fourth terms
of \eqref{eq:long}. The saving common to \eqref{eq:long} and
\eqref{eq:short} is
\begin{equation}\label{eq:saving}
\begin{aligned}
 \sigma=\min\bigg\{&\ell,\frac{f-u+\ell-h}{2},\frac h2,
 \frac{h+\ell-u}{2},\\
 &\frac{3h-f+u-\ell}{2},\frac{3h-f+6u}{4},g,\frac f2\bigg\}.
\end{aligned}
\end{equation}
Writing $\mu=G_{q-2,j+1}$ we may thus take
\begin{equation}\label{eq:recurpowers}
\begin{aligned}
 G_{q,j}=\max\big\{&G_{q,j+1}+u-b,\ \mu,\ \mu+h-b,\\
                  &\mu+2h-b-3a/2,\ \mu+2h-b-3u-\sigma\big\}.
\end{aligned}
\end{equation}
There is at most one factor $1+t$ at order six and at most two
at order eight. This follows by induction from \eqref{eq:nearfar},
since the near part has no new such factor.

One can see the origin of the separation parameters by considering
the last split when $z\ge1/3$. Then $h=g$, $f=1/3$, and for both
$q=6$ and $q=8$ the child exponent exceeds $\mu$ by $4g/3$.
Balancing the first and last entries of \eqref{eq:recurpowers}
with $\sigma=\ell$ gives $4u+\ell=2g/3$. Substituting the choice
of $\ell$ yields $13u=f-g$, or $u=(1-2z)/26$. We use this same
affine choice for $z<1/3$ and keep all five entries in the maximum.
Table~\ref{tab:u} gives all five choices in the order in which the
moments are evaluated.

\begin{table}[ht]
\centering
\caption{Separation parameters and values at $z=39/116$. The last
two columns are evaluated at this endpoint.}
\label{tab:u}
\begin{tabular}{@{}cccc@{}}
\toprule
$(q,j)$ & $u(z)$ & $\ell=\sigma$ & $G_{q,j}$\\
\midrule
$(6,3)$ & $(1-2z)/26$       & $425/6786$       & $2563/13572$\\
$(6,2)$ & $(1285-3168z)/6084$ & $10801/176436$  & $5023/44109$\\
$(8,3)$ & $(1-2z)/26$       & $425/6786$       & $1877/4524$\\
$(8,2)$ & $(25-36z)/468$    & $22/377$         & $1499/4524$\\
$(8,1)$ & $(3157-4728z)/26364$ & $115759/2293668$ & $14280/63713$\\
\bottomrule
\end{tabular}
\end{table}

The strict inequalities $0<u<\min(b,a/2)$ and
$0<\ell<\min(h,a/2)$ follow by substitution at $143/500$ and
$39/116$. In fact $\sigma=\ell$ throughout this interval.
The first and fifth entries in \eqref{eq:saving} are equal by
$3\ell=3h-f+u$. Subtracting $\ell$ from each of the other six
entries gives concave functions, since $g$ is the minimum of
two affine functions. The smallest of these differences over
both endpoints and all five rows of Table~\ref{tab:u} is
$5/54288>0$. Each $G_{q,j}$ is a maximum of affine functions by
induction. In particular
\begin{equation}\label{eq:tabloss}
\begin{array}{c|cccc}
 z&143/500&482/1683&1/3&39/116\\ \hline
 G_{8,1}&4076/38025&8368/77571&8371/39546&14280/63713
\end{array}
\end{equation}
and $G_{8,1}<2z/3$ on the entire interval. The right endpoint
margin in this last inequality is $1/127426$.

\subsection{Other multiplicities and the angular maximum}
We finish the proof of Proposition~\ref{prop:mainmoment}.
We first record which weights may be used in the square sum.
Let $\mathcal V$ be either the class of arbitrary fixed coefficients
of modulus at most one or the class $\mathcal W_{D_f}$. Retain
the prescribed arithmetic restrictions. For $P$ of width
$\delta_{j-1}$ write
\[
 N_j(P;\mathcal V)=\sup_{a\in\mathcal V}
       \|S_{P,a}\|_{L^8_\#(\TT^2\times\cR_j)}.
\]
For $j=1,2,3$ one has
\[
 N_j(P;\mathcal V)^2\lesssim
     \sum_{I\subset P}N_{j+1}(I;\mathcal V)^2+O(Y^{-90}),
\]
where the sum is over immediate children. Indeed, fix the initial
weight and a normalized mode of the forward change of variables.
Put $p_{\cC^0}=|\cC^0|/|\cR_j|$ and
$A_{I,\cC^0}=\cA_{\cC}(|G_I|^8)$. After \eqref{eq:squares} on
each cell, Minkowski's inequality gives
\[
 \left(\sum_{\cC^0}p_{\cC^0}
       \left(\sum_{I\subset P}A_{I,\cC^0}^{1/4}\right)^4\right)^{1/4}
 \le\sum_{I\subset P}\left(\sum_{\cC^0}p_{\cC^0}A_{I,\cC^0}\right)^{1/4}.
\]
Apply \eqref{eq:reassemble} separately to each child, taking the
rapidly decreasing tail there to be $O(Y^{-500})$. Both changes
of variables preserve the chosen class after normalization of
the modes. Summing these bounds with the common summable majorants
and taking the supremum over the initial weight proves the claim.
For partial first-generation caps we will use $\mathcal W_{D_f}$
throughout, so the resulting weights on the finest caps retain
the smoothness needed in Proposition~\ref{prop:cap}.

For $g(\ell,h)>P_f$ split into dyadic groups
$g(\ell,h)\asymp G$ with $G>P_f$, cutting a boundary group at
$P_f$ if necessary. Here we may use arbitrary bounded fixed
coefficients. Order the points by slope, with any fixed order for
ties. The points in any angular interval form a consecutive block.
Finite Fourier expansion of the block indicator, with a modulus
larger than twice the number of points, yields coefficients bounded
by $C/(1+|j|)$ for centered representatives $j$, uniformly in both
endpoints. Taking the maximum costs only a logarithm.
When $P_f<G\le\sqrt{M_3}$, a last cap contains $O(M_3/G^2)$ rays.
At fixed $V$, split it by the quadratic square sum at order six
to width $H_A^{-1/2}$. If $n_i$ counts the rays in one such
interval, then
\[
 \max_i n_i\ll 1+\frac{W^2 H_A^{-1/2}}{G^2}
       \ll1+\frac{H_A^{-1/2}}{D_f}\ll1,\qquad
 \sum_i n_i\ll \frac{M_3}{G^2}.
\]
Horizontal orthogonality and the trivial supremum bound give
an $L^6$ norm $\ll(n_iG)^{5/6}$. Cubing the sum of
the squared norms bounds the sixth moment by $\lesssim M_3^3/G$,
as in \cite[(8.2)]{Hu}. The point count $O(M_3/G)$ then gives
a normalized eighth moment $\lesssim M_3/G^3$. After the cubic
square sums its exponent is bounded by $m_3-3g$. This is covered by
\eqref{eq:recurpowers}, since
\[
 m_3-3g < m_3+\tfrac23(2z-1/2)
            +u_{8,3}+u_{8,2}+u_{8,1}-a_3\le G_{8,1}.
\]
The strict inequality is affine on either side of $1/3$ and follows
at $143/500,1/3,39/116$. The second inequality uses the near term
at each of the three steps.

For $G>\sqrt{M_3}$ each last cap has $O(1)$ rays. At most
$O(1+W^2/G^2)$ such caps are occupied. The square sum and the
individual eighth norms give
\[
 \lesssim G^{7/8}(1+W^2/G^2)^{1/2}\ll W+L^{7/8}\ll Wt
\]
for the unnormalized norm, since $G\ll L\asymp Wt$.
This handles the larger multiplicities.

It remains to take the angular maximum for $g(\ell,h)\le P_f$.
The complete first-generation caps of any interval are a union of
at most two dyadic blocks at each scale. For a fixed scale let $f_B$
be the sum on a block. The integral of $\max_B|f_B|^8$ is bounded by
the sum of the eighth moments, which in turn is at most the mean
eighth moment of $\sum_B\epsilon_B f_B$ over independent signs.
Indeed, pointwise,
\[
 \sum_B|f_B|^8\le\left(\sum_B|f_B|^2\right)^4
  =\left(\mathbb E_\epsilon\left|\sum_B\epsilon_B f_B\right|^2\right)^4
  \le\mathbb E_\epsilon\left|\sum_B\epsilon_B f_B\right|^8.
\]
The signs are constant on each direct child, so \eqref{eq:Z} applies without changing the smoothness.
Summing over the logarithmically many scales gives the required
bound for the complete caps.

There are at most two incomplete first-generation caps. Within each
one, apply the same sign argument to complete $D_f$ intervals.
Use only the cubic square sums down to $\delta_3$ followed by
\eqref{eq:terminalpowers}. These estimates allow independent signs
on the $D_f$ intervals. Summing the eighth powers over all possible
first-generation caps and dividing by $W^8$ costs
\[
 \lesssim \delta_1^{-1}M_1^4 W^{-8}Y^{G_{8,4}}
 \lesssim Y^{G_{8,4}-3a_1}\lesssim1 .
\]
The exponent $G_{8,4}-3a_1$ is convex and takes the values
$-16/75$ and $-11/261$ at the two endpoints.
The remaining partial $D_f$ intervals each cost
$\lesssim P_f^{5/3}\lesssim W$ pointwise. Finally
$(1+t)^{2/8}\ll t$, so the grid losses fit in \eqref{eq:maximal}.
This proves Proposition~\ref{prop:mainmoment}. \hfill$\square$

\section{Combining the spacing estimates}\label{sec:global}

We prove Theorem~\ref{thm:main}. Return to the exponents of $T$ in
Section~\ref{sec:reduce}. Put $s_0=7\beta/2-1=37/425$ and
\begin{equation}\label{eq:partition}
 (p_0,p_1,p_2,p_3,p_4)=
 \left(\frac{1563}{2500},\frac{1277}{2000},\frac{659}{1000},
             \frac{1683}{2500},\frac{58}{85}\right).
\end{equation}
The choice of $p_4$ comes from $(10-p_4)/30=\beta$.
We must check all $p\le1-\beta$, including blocks with $m<1/2$.

\subsection{The classical and inverse estimates}
The two inequalities in \cite[(2.2)]{CGZZ} give the exponents
$2(1+h)/7$ and $(13p+3m)/31$ for \eqref{eq:block}. The additional
term $M^2/(HT)$ is at most one. These bounds suffice
if $h\le s_0$ or $p\le p_0$, since
\[
 2(1+s_0)/7=\beta,\qquad
 (13p_0+3/2)/31=24069/77500<\beta.
\]
For the rest suppose $h\ge s_0$. On $p_0\le p\le p_1$ use the
inverse-spacing argument of \cite[\S\S3--4]{CGZZ}, in the variable
length form explained in \cite[\S9]{Hu}. Set
\[
 x=(1+11p)/15+\eta,\qquad J=\lceil T^x/M\rceil,\qquad U=\rho/M .
\]
For completeness, with $a=\rho^5/(MJ)^6$ and $b=\rho^4/(MJ)^5$
the strict size tests in that argument reduce to negativity of
\begin{equation}\label{eq:inverse}
\begin{gathered}
 1/2-x,\quad x-p,\quad 5p-6x,\quad 5/2-4p,\quad 4p-5x,\quad p+2-5x,\\
 5p-4x-1-s_0,\quad 9p-1-9x,\quad 6p+3/2-10x,\quad 7x-6p .
\end{gathered}
\end{equation}
At $\eta=0$ the maxima of these ten quantities at $p_0$ and $p_1$
are $-1/3750$ and $-169/10000$, respectively. Each test is affine
in $p$, so all ten remain strict for sufficiently small $\eta>0$.
In particular, $J$ grows by a power of $T$, $MJ\asymp T^x$, and
\[
 J/U\asymp T^{x-p},\qquad \rho(J/U)^7\asymp T^{7x-6p},
 \qquad \rho(J/U)^6=1/a,\qquad \rho/U^5=M^5/\rho^4 .
\]
This verifies the scale requirements in \cite[(3.11)]{CGZZ}.
For \cite[(4.2)]{CGZZ} use $1+s_0-p\le m\le 1/2$ to obtain
\[
\begin{aligned}
 UJ^{-5}&=\rho M^4/(MJ)^5\ll T^{p+2-5x},\\
 Jb&=\rho^4/(M(MJ)^4)\ll T^{5p-4x-1-s_0},\\
 HJb^2&=\rho^9/(T(MJ)^9)\ll T^{9p-1-9x},\\
 \rho b^2/U^3&=\rho^6 M^3/(MJ)^{10}\ll T^{6p+3/2-10x},\\
 \rho b/(HU^3)&=T M^2\rho/(MJ)^5\ll T^{p+2-5x},\\
 H\rho b^3/U^3&=\rho^{11} M^4/(T(MJ)^{15})\ll T^{11p+1-15x}=T^{-15\eta}.
\end{aligned}
\]
Also $H/U=M^2/T\le1$. In the branch where the integer nearest
the fourth coefficient difference is zero, the last term of
\cite[(4.5)]{CGZZ} is $HU b^3=aHJb^2=o(1)$.

To detail the dependence on the varying length, in the nonzero
branch of \cite[(4.7)--(4.18)]{CGZZ} let $r_1$ be the relative
dual difference, with $U^4/\rho\ll r_1\ll a$.
Then $b/r_1\ll UJ^{-5}=o(1)$. For the cutoff
$Q_1=\lfloor c\rho b r_1/U^3\rfloor$, with small fixed $c>0$,
the case $Q_1<2$ costs $O(1+H\rho b^3/U^3)$ after normalization
by $HU$. Otherwise
\[
 Q_1Hb^2/r_1\ll cH\rho b^3/U^3,\qquad
 Q_1/(Hr_1)\ll\rho b/(HU^3)=o(1).
\]
Here $Q_1/(Hr_1)$ tends to zero by a power of $T$. Since $Q_1\ge2$,
$Hr_1$ grows by a power of $T$, and $Q_1/H\ll r_1$. These bounds
justify the derivative ranges and the second spacing count in
\cite[(4.13)--(4.17)]{CGZZ}. The last two errors in the
normalized count are bounded by
$O((\rho b^2/U^3)^{1/2}+(Q_1/(Hr_1))^{1/2})$.
These bounds and the diagonal estimate give the input
$\lesssim HU$ of \cite[(3.4)]{CGZZ}. Its two exponents are
$x-p/2$ and $(1+8p+6x)/30$. The maximum at the left and right
endpoints with $\eta=0$ is respectively
\[
 57203/187500,\qquad15529/50000 .
\]
Both are strictly below $\beta$, so the same is true for sufficiently
small $\eta>0$.

\subsection{Standard lengths and an exponent pair}
We may now suppose $p\ge p_1$. Up to arbitrarily small losses,
the $B$-process applied to the exponent pair
$(771/8116,1499/2029)$ of Sargos \cite[p.~285]{Sargos} gives
\[
 (k,l)=(969/4058,4829/8116).
\]
For each $j\asymp H$ the phase $jT/(4x)$ has derivative of
magnitude $\asymp\rho/M\ge T^{p_1-1/2}$ up to fixed factors, and
its higher derivatives are those of a reciprocal monomial.
The resulting exponent for \eqref{eq:block} is $kp+(l-k)m$,
uniformly on the interval of summation.
For $m\le2/5$ it is at most
$k(1-\beta)+(l-k)2/5=15578/50725<\beta$. Hence take $m>2/5$.

The three powers of $T$ in the standard lengths of
\cite[(5.1)]{CGZZ} are
\[
 n_{\rm I}=m+(22\tau-17)/35,\quad
 n_{\rm II}=(m+5\tau-1)/7,\quad
 n_{\rm III}=(5m+\tau-2)/3 .
\]
With $A_0=(8p-5)/35$ and $D=5-p-10m$,
\[
 n_{\rm II}-n_{\rm I}=3D/35,\qquad
 n_{\rm III}-n_{\rm I}=A_0-D/15.
\]
For this use of \cite[(5.4)]{CGZZ} we retain the constants and
rounding in \cite[(5.1), (5.3)]{CGZZ}. In particular
\[
 N_{\rm I}=2^{18/35}T^{n_{\rm I}},\qquad N_{\rm II}=T^{n_{\rm II}},
 \qquad N_{\rm III}=2T^{n_{\rm III}} .
\]
Use $\lceil N_{\rm I}\rceil$ when $D\le0$, equivalently $HM^9\ge T^4$,
and $\lceil\min(N_{\rm II},N_{\rm III})\rceil$ otherwise.
We label branches II and III according to which exponent is
smaller. If the constants reverse the order of the lengths, the
actual choice is still comparable to $T^{\min(n_{\rm II},n_{\rm III})}$.
The original partition in \cite{CGZZ} used a different target
exponent, so we verify the required bounds here. On
$\beta\le\tau\le1-p_1$, put $s'=\max(s_0,2/5-\tau)$.
The least standard power is at least
\[
 \min\left\{\tau+s_0+\frac{22\tau-17}{35},\
       \frac{6\tau+s_0-1}{7},\ \frac{6\tau+5s'-2}{3}\right\}.
\]
For the six ratios in Table~\ref{tab:standard} the powers are
bounded above by the larger entry of the indicated pair, by the
calculation in \cite[\S5.2]{CGZZ} and \cite[\S9]{Hu}.
Indeed, on branch I use $m\ge(4+\tau)/10$. On the other branches
$m<(4+\tau)/10$. There one may use $n\le n_{\rm III}$ for $H/R^2$
and $HN^3T/M^4$, and $n\le n_{\rm II}$ for $N/M$, where $n$ denotes
the exponent of $N$. For $H/N$ and $R/H$ take the larger bound from
the two choices of $n$. The last row uses
\[
 n=\min(n_{\rm II},n_{\rm III})\le
 \tfrac7{16}n_{\rm II}+\tfrac9{16}n_{\rm III}
 =m+\tau/2-7/16 .
\]
At the three breakpoints we obtain
\[
\begin{array}{c|ccc}
 \tau&\beta&2/5-s_0&1-p_1\\ \hline
 \text{Lower bound on }n &44/425&133/1275&21353/119000\\
 \text{Largest ratio exponent bound}&-8/1275&-11/1275&-27/4000
\end{array}
\]
Piecewise affinity
gives the size conditions throughout. These strict inequalities
suffice for the fixed constants in Watt's second-spacing bound as
used in \cite[\S5.2]{CGZZ}. For the first-spacing estimate of
\cite[\S5.3]{CGZZ}, set $\eta_1=C R^2/(NH)$. Since $L\gg H/R$,
$K/L\asymp N/H$, $\eta_1K\asymp C Q/H$ and
$\eta_1KL\asymp C(Q/R)^2$, we have $1\le L<K\le\eta_1^{-1}\le KL$
by choosing $C$ large and then $c_*$ small in $R\le Q\le c_*H$.

\begin{table}[ht]
\centering
\caption{Upper bounds for the exponents of the standard-length ratios.}
\label{tab:standard}
\begin{tabular}{@{}lcc@{}}
\toprule
Ratio & First entry & Second entry\\
\midrule
$H/R^2$ & $(8-33\tau)/70$ & $(1-3\tau-s_0)/3$\\
$H/N$ & $(17-57\tau)/35$ & $(2-6\tau-2s_0)/3$\\
$R/H$ & $3(8\tau-3)/35$ & $(3\tau-2s_0-1)/6$\\
$N/M$ & $(22\tau-17)/35$ & $(-\tau-6s_0-1)/7$\\
$HN^3T/M^4$ & $(31\tau-16)/35$ & $(\tau-1)/5$\\
$H^2N^3/(MR^4)$ & $(8\tau-3)/7$ & $(8\tau-3)/16$\\
\bottomrule
\end{tabular}
\end{table}

If the first term of \cite[(5.4)]{CGZZ} has exponent $c$, the
second has exponent $3c/2-\tau/2$. Hence $c\le\beta$ suffices.
On branch III, $c=(14-4p-7m)/27$. The minimum of $c$ and
$kp+(l-k)m$ is largest at their intersection as functions of $m$.
The intersection value is
\[
 \frac{14(l-k)+(11k-4l)p}{7+27(l-k)} .
\]
Since $11k>4l$ and $p\le1-\beta$, this is less than $\beta$ by
\[
 \frac{10l-3k}{7+23l-16k}=\frac{6068}{19553}<\beta.
\]
This comparison uses the exponent-pair estimate for the entire sum
when $c>\beta$.

On branches I and II, \cite[(5.5)]{CGZZ} gives respectively
$(10-p)/30$ and $(2m+1)/6$. These can be written jointly as
$(10-p-D_+)/30$. Thus the standard estimate suffices whenever
$p+D_+\ge p_4$. On all remaining blocks,
\begin{equation}\label{eq:remaining}
 p_1\le p\le p_4,\qquad -p\le D\le105A_0/16,\qquad D_+\le p_4-p.
\end{equation}
The upper bound $105A_0/16$ follows from $n_{\rm II}\le n_{\rm III}$
for $D>0$. The lower bound is $m\le1/2$.

\subsection{The uniform length in the three remaining intervals}
Choose \eqref{eq:uniform}. For the first interval we enlarge
\eqref{eq:remaining} to $-p\le D\le105A_0/16$ and for the next
two to $-p\le D\le p_4-p$ when checking the exponents. The common
size margins are
\[
 n-1/10,\quad r,\quad h-r,\quad n-h,\quad m-n,\quad
 2r-h,\quad 4m-h-3n-1,\quad m-y .
\]
For the first two intervals include $n-r-2w$. Substituting
$m=(5-p-D)/10$, $h=m+p-1$, $n=m-2p/5$ and $2r=3m-n-1$ gives
minimum margins $27/2500,237/12500,19/850$, respectively.
These are linear tests on the two endpoint values of $p$ and the
lower and upper boundaries for $D$. In particular $Y\ll M$,
as needed for the application of the pair count. The common
balance $m+4r-2h-3n=0$ follows identically.
Consequently $H^2N^3/(MR^4)\asymp1$. Here we use the sampling and
pair-count argument in Section~\ref{sec:sampling}, which requires only
the common positive margins above and the identities from
\eqref{eq:uniform}. Watt's bound was used only at the standard
lengths.

In the first two intervals, \cite[(9.1), (9.2)]{Hu} bound precisely
the normalized maximal norms on the stated box, including all
three interval restrictions and the monomial factors. The ratio
$y/w=p/(4p-5/2)$ decreases strictly and has the respective values
\[
 \frac{1277}{108},\qquad \frac{659}{136},\qquad \frac{1683}{482}
\]
at $p_1,p_2,p_3$. Thus the moment ranges used below hold with
strict margins.

The exponent in \eqref{eq:cost} apart from $D_q$ and the power of $t$
is
\[
 m-(h+n)/2+2w/q+D_+/(5q).
\]
We treat the three intervals in turn.

\smallskip
\noindent\emph{The interval $[p_1,p_2]$.}
Here $y>4w$. By \cite[(9.1)]{Hu},
$D_{12}\lesssim t(1+W^2Y^{-1/3})^{1/4}$. Inserting this into
\eqref{eq:cost} gives the exponent
\begin{equation}\label{eq:E12}
 E_{12}=\frac5{12}-\frac p6+\frac{D_+}{60}
                       +\frac14(2w-y/3)_+ .
\end{equation}

\smallskip
\noindent\emph{The interval $[p_2,p_3]$.}
Here $10w/3<y<51w/10$. By \cite[(9.2)]{Hu},
\[
 D_8\lesssim t(1+W^2Y^{-1/2})^{1/4}
                       (1+W^2Y^{-9/16})^{1/8}.
\]
The resulting exponent is
\begin{equation}\label{eq:EH}
 E_{\rm H}=\frac38-\frac p{10}+\frac{D_+}{40}
              +\frac14(2w-y/2)_++\frac18(2w-9y/16)_+ .
\end{equation}

\smallskip
\noindent\emph{The interval $[p_3,p_4]$.}
Here $z=w/y=4-5/(2p)$ runs from $482/1683$ to $39/116$.
Proposition~\ref{prop:mainmoment} and Proposition~\ref{prop:transfer}
give $D_8\lesssim tY^{G_{8,1}(z)/8}$. This time we obtain
\begin{equation}\label{eq:E8}
 E_{\rm shift}=\frac38-\frac p{10}+\frac{D_+}{40}
                +\frac p{40}G_{8,1}\left(4-\frac5{2p}\right).
\end{equation}
Inserting $D_q$ leaves the power $t^{-1+8/q}$, equal to $t^{-1/3}$
for $q=12$ and to $1$ for $q=8$. In all three intervals the
transformation error $M/\sqrt{HN}$ has exponent
$1/2-3p/10\le 1/2-3p_1/10<\beta$.

\begin{table}[ht]
\centering
\caption{Exact endpoint exponents with $D$ at its upper boundary.
The last column is the smaller of the two gaps below $\beta$.}
\label{tab:global}
\begin{tabular}{@{}lccc@{}}
\toprule
Range & Left endpoint & Right endpoint & Smaller gap\\
\midrule
$[p_1,p_2]$ & $24847/80000$ & $3103/10000$ & $1/1360000$\\
$[p_2,p_3]$ & $42117/136000$ & $8446469/27200000$ & $1531/27200000$\\
$[p_3,p_4]$ & $266951431/861900000$ & $2320031/7469800$ & $1/7469800$\\
\bottomrule
\end{tabular}
\end{table}

All three expressions increase weakly with $D$. After substitution
of the upper boundary, each is convex in $p$. Indeed an affine
branch $az+b$ of $G_{8,1}$ contributes
$p(az+b)=(4a+b)p-5a/2$, so the last expression is still a maximum
of affine functions. The endpoint checks in Table~\ref{tab:global}
therefore cover the entire ranges. At the rightmost point the exact
substitution is
\[
 \frac38-\frac1{10}\frac{58}{85}
   +\frac{58}{85\cdot40}\frac{14280}{63713}
 =\frac{2320031}{7469800}
 =\frac{132}{425}-\frac1{7469800}.
\]
The standard estimate on the other side has exponent exactly
$132/425$ there. The strict margin belongs to the shifted estimate
only. Summing the dyadic blocks of \eqref{eq:block} and returning to
\eqref{eq:psi} proves Theorem~\ref{thm:main}. \hfill$\square$

\subsection{Balancing the two estimates at a new endpoint}\label{sec:endpoint-refinement}

We chose $132/425$ for its small denominator. Keeping the parameter
functions in the five recursive steps and moving the boundary between
the standard and shifted estimates gives a slightly stronger result.

\begin{corollary}\label{cor:endpoint-refinement}
For every $\varepsilon>0$ we have
\[
 \Delta(X)\ll_\varepsilon X^{\beta_*+\varepsilon},\qquad
 \beta_*=\frac{55003}{177093}
         =\frac{132}{425}-\frac{1}{75264525}.
\]
\end{corollary}

\begin{proof}
Keep $p_0,p_1,p_2,p_3$ and replace $p_4,s_0$ by
\[
 p_* = 10-30\beta_*=\frac{40280}{59031},\qquad
 s_* = 7\beta_*/2-1=\frac{4405}{50598}.
\]
The right endpoint for the moment estimate is now
\[
 z_*=4-\frac{5}{2p_*}=\frac{5417}{16112}.
\]
We check the enlarged ranges in turn.

\smallskip
\noindent\emph{Sampling and the maximal estimate.}
For $p_3\le p\le p_*$ and $-p\le D\le p_*-p$ we have
$50975/118062\le m\le1/2$. The definitions in
Section~\ref{sec:sampling} give
\[
\begin{aligned}
 n-1/10&\ge 17362/295155,&r&\ge 48999173/737887500,\\
 w&\ge241/6250,& n-h&\ge377/8433,\\
 2r-h&\ge377/16866,&m-y&\ge11621/39354 .
\end{aligned}
\]
We still have $m-n=2p/5$ and $4m-h-3n-1=p/5$. In particular,
\[
 H/R^2+HN^2/(MR^2)\ll T^{-377/16866}.
\]
The proofs of the sampling and maximal estimates therefore give
\eqref{eq:cost} and \eqref{eq:transfer} throughout this range.
At $p=p_*$ we have $n-r-2w=-139/118062$. The argument requires
no positivity condition on this difference.

\smallskip
\noindent\emph{The eighth-moment recursion.}
Extend the right endpoint in \eqref{eq:z} to $z_*$. In the added
range we have $d=1/3$ and $g=z-1/6$. At $z_*$,
\[
 (G_{4,4},G_{6,4},G_{8,4})
  =\left(\frac{139}{24168},\frac{16807}{72504},\frac{33197}{72504}\right).
\]
The inequalities $4g/3\le f_c\le2g$ and $5g/3<z$ still hold.
We have $1-2z_*-a_2=3611/72504$ and
$3a_1-G_{8,4}(z_*)=3055/72504$. In the comparison for intermediate
multiplicities the difference at $z_*$ is
\[
 \left(m_3+\tfrac23(2z-1/2)+u_{8,3}+u_{8,2}+u_{8,1}-a_3\right)
 -(m_3-3g)=\frac{56531}{145008}.
\]
All these comparisons are affine on $[1/3,z_*]$.

With $u(z)$ as in Table~\ref{tab:u}, substitution of $z=z_*$
in \eqref{eq:saving} and \eqref{eq:recurpowers} gives
\begin{center}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}cccc@{}}
\toprule
$(q,j)$ & $u(z_*)$ & $\ell(z_*)=\sigma(z_*)$ & $G_{q,j}(z_*)$\\
\midrule
$(6,3)$ & $203/16112$ & $239/3816$ & $27385/145008$\\
$(6,2)$ & $17033/471276$ & $115405/1885104$ & $11299/99216$\\
$(8,3)$ & $203/16112$ & $239/3816$ & $6685/16112$\\
$(8,2)$ & $51947/1885104$ & $965/16536$ & $17351/52364$\\
$(8,1)$ & $18679/314184$ & $95143/1885104$ & $5417/24168$\\
\bottomrule
\end{tabular}
\end{center}
The minimum of $u,b-u,a/2-u,\ell,h-\ell,a/2-\ell,\sigma$ over the
five steps is $203/16112$ at $z=z_*$ and $32263/9886500$ at
$z=143/500$. These quantities are affine or minima of affine
functions, so all strict scale conditions hold with a fixed positive
margin on the enlarged interval. The six other entries in
\eqref{eq:saving} exceed $\ell$ by at least $1/10944$ throughout this
interval, by the same endpoint comparison as in Section~\ref{sec:rec}.
At $z=1/3$ and $z=z_*$ each step
has $\sigma=\ell$, and the first and fifth entries in
\eqref{eq:recurpowers} agree and attain the maximum. Comparing the
affine expressions successively in the five steps gives the same
conclusion throughout $[1/3,z_*]$. Thus
\[
 G_{8,1}(z)=\frac{28562}{6591}z-\frac{5417}{4394}
 \qquad (1/3\le z\le z_*).
\]
The comparison $G_{8,1}(z)<2z/3$ remains strict to the left of
$z_*$ and becomes an equality there. The proof of
\eqref{eq:maximal} uses only the scale margins above and allows
equality in this last comparison.

\smallskip
\noindent\emph{The other intervals.}
For the classical estimates, $2(1+s_*)/7=\beta_*$, and the other
exponent at $p_0$ is at most $24069/77500<\beta_*$. With $\eta=0$,
the largest entries of \eqref{eq:inverse} at $p_0,p_1$ are
$-1/3750$ and $-169/10000$, respectively. Since
$15529/50000<\beta_*$, we may again choose $\eta>0$ sufficiently
small. For $m\le2/5$ the exponent pair gives
$367833971/1197738990<\beta_*$, and the comparison on branch III
still follows from $6068/19553<\beta_*$. For the standard lengths
we take the larger of the two bounds in each row of
Table~\ref{tab:standard}. The resulting checks are
\begin{center}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}ccc@{}}
\toprule
$\tau$ & Lower bound for $n$ & Largest ratio exponent bound\\
\midrule
$\beta_*$ & $55003/531279$ & $-6667/1062558$\\
$2/5-s_*=79171/252990$ & $79171/758970$ & $-3274/379485$\\
$1-p_1=723/2000$ & $31777031/177093000$ & $-27/4000$\\
\bottomrule
\end{tabular}
\end{center}

Replace $p_4$ by $p_*$ in \eqref{eq:remaining} and bound $D$
as before in each of the three intervals. The smallest scale margins
are $27/2500$, $237/12500$ and $377/16866$, respectively.
Substituting the new parameters into \eqref{eq:E12}, \eqref{eq:EH}
and \eqref{eq:E8} gives the following table. Its last column is
$\beta_*$ minus the larger endpoint exponent in each row.
\begin{center}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lccc@{}}
\toprule
Range & Left endpoint & Right endpoint & Smaller gap\\
\midrule
$[p_1,p_2]$ & $24847/80000$ & $3103/10000$ & $10229/14167440000$\\
$[p_2,p_3]$ & $146247571/472248000$ & $29329619267/94449600000$ & $2277457/40478400000$\\
$[p_3,p_*]$ & $308988439811/997623900000$ & $55003/177093$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
Convexity again extends the endpoint bounds to the full intervals.
In particular, for $1/3\le z\le z_*$ and $D_+=0$ we have
\[
 E_{\rm shift}(p,0)
 =\frac{1373}{13182}+\frac{159517}{527280}p.
\]
Equating this expression to $(10-p)/30$ gives $p=p_*$, with
common value $\beta_*$. This determines the new boundary.
Equality is allowed here because the loss $T^\varepsilon$ can
have an arbitrarily small positive exponent and every strict
scale condition retains a positive margin. Summing the blocks
as in the preceding reduction proves the corollary.
\end{proof}

\end{document}